\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx,booktabs,adjustbox}
\usepackage{amsthm}
\usepackage[
  hypertexnames=false,colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Predictable Spin Diffusion, Snapshot Losses, and Conditional Release Tests in One-Dimensional Integrable Dynamics},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\ImPart}{Im}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}

\begin{document}

\title{Predictable Spin Diffusion, Snapshot Losses, and Conditional Release Tests in One-Dimensional Integrable Dynamics}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 3 January 2027}

\begin{abstract}
When a closed integrable many-body system exhibits diffusive or fluctuating transport, how much of a single later measurement is already fixed by a physically preparable initial record, and what survives when the degree of freedom carrying a stored bit is physically redrawn without altering any untagged later law? In the zero-field easy-axis XXZ chain ($\Delta>1$) at any finite inverse temperature $\beta\ge 0$, initial crossing and spin meters on a thermal purification achieve vanishing limiting mean-square error for any fixed finite menu of volume-first bulk spin increments and diffusing spin waves. Reversing the meter sequence on the chain transfers bounded or clipped scores in total variation. By contrast, any record leaving real conditional states in the longitudinal basis incurs at least $\chi B\tau/2$ for the bulk increment and $(1-e^{-u})/2$ for a broad cosine wave, while at $\beta=0$ a complete sharp longitudinal site snapshot loses strictly more than half ($B_h>B/2$) because spin exchange forbids conserved even diagonal densities. Across the XXZ chain, two transverse-field Ising chains at sharp total quasiparticle number, and classical hard-rod gases, one conditional-release versus physical-redraw test isolates surviving joint correlations at matched untagged output laws, separating detection, local equilibrium, and single-shot prediction.
\end{abstract}
\maketitle

\section{Physical Question and Main Answers}
\label{sec:intro}

Diffusive broadening and fluctuating currents in closed one-dimensional integrable systems admit two sharply distinct interpretations. At the level of macroscopic averages and two-point correlations, a thermal easy-axis XXZ spin chain obeys a diffusive heat kernel with variance rate $B>0$ and static susceptibility $\chi>0$, indistinguishable on untagged local spin trajectories from an open Markovian chain driven by independent stochastic bond swaps at rate $B/2$. At the level of a single release, however, the physical question is sharper: how much of an actual later Born reading is already encoded in a physically preparable initial record, and what happens if one keeps a calibration record $R$, stores one additional bit $Z\in\{-1,+1\}$, and physically randomizes the degree of freedom carrying $Z$ so that every later observation without $Z$ retains the exact same probability law at fixed $R$?

Our main results resolve this question quantitatively in the homogeneous zero-field easy-axis XXZ chain ($\Delta>1$) and calibrate the underlying quantum and classical mechanisms against two analytically tractable controls: the paramagnetic transverse-field Ising chain and the one-dimensional gas of equal-mass hard rods.

First, for the easy-axis XXZ chain at any fixed finite inverse temperature $0\le\beta<\infty$, spin diffusion is completely predictable in mean-square risk from physically realizable initial meters. Using the same-chain mean-square operator approximations for bulk spin increments and diffusing spin waves established in Ref.~\cite{WenXXZ} (Secs.~D5--D7.1 and D9.3, Eqs.~(25) and (36)--(37)), we construct finite-width Gaussian meters acting on finite local representatives of the incoming crossing charges and longitudinal spin densities. Preparing the conditional ensemble via transposed effects on a thermal purification---or, for bounded and clipped tests, via reversed-order Gaussian measurements directly on the chain---drives the actual Born mean-square prediction error to zero on any fixed finite menu of clocks and probes in the ordered thermodynamic, scaling, and refinement limits (Theorem~\ref{thm:xxz-zero}). Crucially, the microscopic input is a strong operator approximation on the same chain, not an unconditional nonlinear response expansion or a match of two-point heat kernels.

Second, restricting the initial record imposes sharp, strictly ordered prediction losses. Any initial preparation whose conditional states are real in the longitudinal product basis is obstructed by time orientation and must incur at least $\chi B\tau/2$ for the bulk increment for a bulk increment of duration $\tau T$ and $(1-e^{-u})/2$ for a broad normalized cosine wave at $u=k^2 B\tau$; adding a discrete refinement of conditional entropy $b\in[0,1]$ bit lowers the optimal risk along an exact quantile curve that reaches zero only at $b=1$ (Theorem~\ref{thm:xxz-real}). Taking instead a complete sharp longitudinal site photograph of the infinite-temperature ($\beta=0$) chain leaves strictly more than half of the bulk-increment power unresolved: writing $\mathcal{D}$ for diagonal projection onto all longitudinal spin words, $B_z=\int\|\mathcal{D}b(u)\|^2\,du$ satisfies $B_z<B/2$ and hence $B_h=B-B_z>B/2$, because nonzero spin exchange excludes every conserved even diagonal spatial vector (Theorem~\ref{thm:xxz-snap}). The resulting optimal single-shot risks over all, possibly size-dependent nonlinear decoders of the complete snapshot are $\chi B_h\tau>\chi B\tau/2$ and $1-e^{-u B_h/B}>1-e^{-u/2}>(1-e^{-u})/2$, strictly below the full-loss open symmetric-exclusion control ($\chi B\tau$ and $1-e^{-u}$). At a single clock the snapshot conditional law agrees with a Gaussian replacement on conditional means and every fixed-frequency characteristic function in snapshot $L^2$, yet the discrete bulk increment and its continuous Gaussian replacement maintain conditional total-variation distance identically equal to $1$ at every finite size.

\begin{table*}[t]
\caption{\label{tab:overview}Summary of the four realizations of the unified conditional-release versus physical-redraw protocol across the three integrable models. State matching $\mathcal{R}_R(\rho_{R,z})=\bar{\rho}_R$ is exact at preparation in every case; the XXZ, Ising, and equilibrium-tracer contrasts are scaling limits, whereas the selected hard-rod wall-pair contrast is exact once the distance screen holds.}
\footnotesize\setlength{\tabcolsep}{2pt}\begin{ruledtabular}
\begin{tabular}{llll}
System & Retained record $R$ & Bit $Z$ and redraw & Late score and contrast \\
\hline
XXZ chain ($\beta=0$) & Magnetizations $\mathbf{M}$; energy- & Sign of $\mathbf{e}$; shared fair coin & Bulk spin increment; \\
 & current orbit $\{\mathbf{e},-\mathbf{e}\}$ & reflects all triples & $J^3\Delta/48$ (gain $\ge\frac{J^2\Delta^2}{12v_*(1+2\Delta^2)}$) \\[3pt]
Two Ising rings & Quartets $(r_1,r_2)$ and total & Sign of $\sum_k(M_{k,1}M_{k,2}^\dagger+\text{h.c.})$; & Centered squares; \\
 ($h=\pi/2$) & quasiparticle count $K$ & random $I$ or $e^{i\pi Q_2/2}$ on chain~2 & $|\widehat{\mu}(\tau)|^2/2$ without energy meter \\[3pt]
Hard-rod wall gas & Skeleton, left file, right pairs, & Order $Z=\ell_a\sgn(y_b-y_a)$; & Mean $(F_a+F_b)/2$; \\
 (fixed bias $\theta$) & unordered; other lines and flags & $(1+\theta)^2:(1-\theta)^2$; $y'=z-tv'$ & $(1-\theta^2)^2/(1+\theta^2)^2$ ($0.36$ at $\theta=1/2$) \\[3pt]
Equilibrium rod & Positions, tag velocity, unordered & Band-sign product $\sigma$; & $\sin(Q_T/\sqrt{VT})$ of tracer; \\
 pinned at origin & mirror pairs $\{v_{-n},v_n\}$ & resample one band & $-0.003879925$ (three bands, $s=\lambda=1$)
\end{tabular}
\end{ruledtabular}
\end{table*}

Third, a single operational test---conditional release versus physical redraw at fixed $R$---unifies these prediction limits with direct detection and local-equilibrium diagnostics across all three models (Table~\ref{tab:overview}). In the infinite-temperature XXZ chain, measuring commuting triple magnetizations and energy currents on disjoint three-site blocks and reflecting the outer sites of every measured triple with one shared fair coin yields a bulk spin-current contrast of $J^3\Delta/48$ without invoking any diffusion theorem (Theorem~\ref{thm:xxz-triple}). In the paramagnetic transverse-field Ising chain, which acts as a quantum phase control, two aligned samples measured at sharp total quasiparticle number retain a relative phase erased by a $\pi/2$ rotation of one chain, giving a limiting current-fluctuation contrast $|\widehat{\mu}(\tau)|^2/2$ that responds differently to Gaussian energy resolution, sharp total energy, and sharp individual number (Theorem~\ref{thm:ising-joint}), alongside an exact field boundary at $h=2$ and a bit-basis coherence obstruction (Proposition~\ref{prop:ising-obs}). In classical hard rods, which act as a deterministic classical control, independent thermal reservoirs and any fixed absolutely continuous entrance produce local generalized Gibbs equilibrium in total variation, whereas a single coupled entrance preserves both entire thermal half-lines and all mean flight and contact currents yet violates local equilibrium at linear mutual-information cost---even for a smooth constant profile meeting all hypotheses of Boldrighini, Dobrushin, and Sukhov~\cite{BDS1983} (Theorem~\ref{thm:rod-local}). Holding that coupled loading fixed and conditionally reassigning two incoming velocities at their exact conditional odds yields a finite-size pair contrast of $0.36$ at $\theta=1/2$ that vanishes upon delaying the camera (Theorem~\ref{thm:rod-release}). Finally, conditioning a classical equilibrium hard-rod tracer on all positions, the tag velocity, and unordered mirror velocity pairs leaves $(\sqrt{2}-1)/2\approx 20.71\%$ of the tracer variance unresolved, with negatively correlated successive residual increments that rule out fresh Brownian driving even though the total tracer covariance is Brownian (Theorem~\ref{thm:tracer}).

Together, these results separate three questions that are often conflated in discussions of hydrodynamic noise and relaxation: \emph{detection} requires only one joint observation of $(R,Z,Y)$ that separates conditional release from physical redraw; \emph{local equilibrium} governs the complete probability law inside a fixed physical window; and \emph{prediction} quantifies the irreducible mean-square error of a single final reading. Complete technical statements and full proofs are organized across five self-contained parts of the Supplemental Material (Part~I: technical summary, Secs.~1--6; Part~II: conditional release protocol, Secs.~1--4; Part~III: Ising energy-current phase, Secs.~1--7; Part~IV: hard-rod local equilibrium and information, Secs.~A--G and BDS83; Part~V: XXZ preparation, snapshots, and mechanical tracer, Secs.~D0--D9), whose section and equation numbering remain local to each part.

\section{Conditional Release Versus Physical Redraw and Methodological Framework}
\label{sec:protocol}

\subsection{The two-arm release experiment}
\label{subsec:two-arm}

Consider a physical preparation instrument that produces a retained classical record $R$ (including any selection or guard flags) together with one stored binary label $Z\in\{-1,+1\}$. Conditional on $R=r$, write $\pi_z=\Pr(Z=z\mid R=r)$ and denote by $\rho_{r,z}$ the normalized physical state \emph{after} this instrument (a density operator in the quantum models, including all systems subsequently used, or a probability measure on the incoming phase-space file in the classical gas). Discarding $Z$ at fixed $R=r$ yields the common post-instrument reference state
\begin{equation}
\bar{\rho}_r = \sum_{z\in\{-1,+1\}} \pi_z\,\rho_{r,z}.
\label{eq:ref-state}
\end{equation}

After the common preparation instrument, draw a fair arm coin $A\in\{0,1\}$ independently of $(R,Z)$ and the preparation:
\begin{itemize}
\item At $A=0$ (conditional release), leave the conditional state $\rho_{r,Z}$ untouched.
\item At $A=1$ (physical redraw), apply a physical channel $\mathcal{R}_r$ satisfying
\begin{equation}
\mathcal{R}_r(\rho_{r,z}) = \bar{\rho}_r \qquad \text{for every } z \text{ with } \pi_z>0,
\label{eq:redraw}
\end{equation}
using random coins independent of $A$ and of the preparation.
\end{itemize}
Both arms then undergo the same closed (or specified) dynamics for the same duration and are measured by the same final detector yielding output $Y$. Crucially, the detector has no access to $A$, $Z$, any hidden source register, or the redraw coins. Before opening the arm and tag log, one computes a common calibrated score $f(R,Y)$ (also written $\Phi(R,Y)$ when emphasized as a composite statistic) and only afterward forms the signed arm contrast
\begin{equation}
W_f = 2(-1)^A Z\, f(R,Y).
\label{eq:W-score}
\end{equation}
Figure~\ref{fig:arms} illustrates the common instrument sequence.

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{Arms.pdf}
\caption{\label{fig:arms}Two-arm conditional-release versus physical-redraw instrument sequence. A common preparation outputs a retained calibration record $R$, a saved bit $Z=\pm 1$, and conditional state $\rho_{R,Z}$. An independent fair coin $A\in\{0,1\}$ either keeps $\rho_{R,Z}$ ($A=0$) or applies a physical redraw channel $\mathcal{R}_R$ mapping both $\rho_{R,+}$ and $\rho_{R,-}$ onto their post-instrument mixture $\bar{\rho}_R$ ($A=1$). Identical evolution and a blind detector producing $Y$ guarantee the exact same untagged output law at fixed $R$ in both arms, while allowing a change in the joint $(Z,Y)$ correlation measured by $W_f=2(-1)^A Z f(R,Y)$.}
\end{figure}

Write $m_z(r)=\mathbb{E}_0[f(r,Y)\mid R=r,Z=z]$ for the conditional mean in arm~0, $v(r)=4\pi_+\pi_-=1-(\pi_+-\pi_-)^2$ for the conditional variance factor of $Z$, and $\mathcal{L}_i$ for the joint observable law of $(R,Z,Y)$ in arm~$i\in\{0,1\}$, with conditional detector laws $\nu_\pm$ given $(R=r,Z=\pm 1)$ in arm~0. Denote by $\|\mu-\nu\|_{\mathrm{TV}}=\sup_E|\mu(E)-\nu(E)|$ the total-variation distance.

\begin{proposition}[Two-arm contrast, prediction gain, and arm TV]
\label{prop:release}
Under condition~\eqref{eq:redraw}:
\begin{enumerate}
\item[(i)] \emph{Exact untagged equivalence.} At every fixed $R=r$, averaging over $Z$ yields the identical state $\bar{\rho}_r$ in both arms. Consequently, every subsequent observation or adaptive sequence of common measurements without access to $Z$ has the exact same conditional distribution in both arms.
\item[(ii)] \emph{Centered conditional contrast and sampling.} For any integrable score $f(R,Y)$,
\begin{equation}
C_f(r) = \mathbb{E}[W_f\mid R=r] = 2\pi_+\pi_-\bigl(m_+(r)-m_-(r)\bigr),
\label{eq:C-contrast}
\end{equation}
which automatically subtracts the product of conditional means even when $\pi_+\ne\pi_-$. If $|f|\le L_0$, then the empirical average of $n$ independent releases estimates $\mathbb{E}W_f$ within $\delta>0$ except with probability at most $2\exp[-n\delta^2/(8L_0^2)]$.
\item[(iii)] \emph{Squared-error prediction gain.} For any square-integrable fixed feature $f(R,Y)$, the reduction $\mathcal{G}_f$ in optimal mean-square prediction error of $f$ in arm~0 upon adding $Z$ to $R$ obeys
\begin{equation}
\mathcal{G}_f = \mathbb{E}\!\left[\frac{C_f(R)^2}{v(R)}\right]
= \sup_{a}\frac{(\mathbb{E}W_{af})^2}{\mathbb{E}[a(R)^2 v(R)]},
\label{eq:gain}
\end{equation}
with $0/0\equiv 0$ on degenerate fibers and the supremum taken over bounded record calibrations $a(R)$ with positive denominator.
\item[(iv)] \emph{Total-variation separation.} The joint arm laws obey
\begin{equation}
\begin{aligned}
\|\mathcal{L}_0-\mathcal{L}_1\|_{\mathrm{TV}}
&= \mathbb{E}\bigl[2\pi_+\pi_-\|\nu_+-\nu_-\|_{\mathrm{TV}}\bigr] \\
&= \sup_{0\le f(R,Y)\le 1}\mathbb{E}W_f.
\end{aligned}
\label{eq:tv-id}
\end{equation}
\end{enumerate}
\end{proposition}

The proof mechanism is elementary and exact (Supplemental Material, Part~II, Sec.~1, Eqs.~(1)--(2b)). In arm~1, Eq.~\eqref{eq:redraw} makes $Z$ and $Y$ conditionally independent given $R$ (they can still correlate marginally through $R$), so $\mathbb{E}_1[Z f\mid r]=(\pi_+-\pi_-)\sum_z \pi_z m_z(r)$, while $\mathbb{E}_0[Z f\mid r]=\pi_+ m_+(r)-\pi_- m_-(r)$; subtracting and factoring the arm probability $1/2$ yields Eq.~\eqref{eq:C-contrast}. Equation~\eqref{eq:gain} follows from $\pi_+\pi_-(m_+-m_-)^2=C_f^2/v$ via Cauchy--Schwarz and clipped approximants to $a=C_f/v$; importantly, even if the conditional odds are unknown and no microscopic record $r$ is ever observed twice, any single record calibration $a(R)$ yields a valid lower bound $(\mathbb{E}W_{af})^2/\mathbb{E}[a(R)^2]$ since $v\le 1$, avoiding sign cancellation across records. Equation~\eqref{eq:tv-id} uses the fact that the signed differences between $\mathcal{L}_0$ and $\mathcal{L}_1$ on the $Z=+1$ and $Z=-1$ slices are exact opposites, $\pm\pi_+\pi_-(\nu_+-\nu_-)\,d\Pr_R$, so taking $f$ to be the indicator of the Hahn positive set of $\nu_+-\nu_-$ on $(R,Y)$ saturates the supremum.

Notice the conceptual distinction between \emph{forgetting} $Z$ and \emph{physically redrawing} it. Deleting $Z$ from a log leaves its correlation with $Y$ intact for anyone holding a backup copy of $Z$. Applying $\mathcal{R}_R$ destroys the correlation between $Z$ and $Y$ given $R$ even with the backup, without changing $\bar{\rho}_R$. Thus $\mathbb{E}W_f\ne 0$ cleanly rejects conditional resampling blind to $Z$ for the specified coupling, while leaving untouched what cannot be resolved without further access.

\subsection{Operational methods and distinctions}
\label{subsec:methods}

Four methodological distinctions organize the proofs across all three models and guard against conflating inequivalent claims.

\emph{Thermal preparation versus projective record.}---At infinite temperature ($\rho=I/d$), a sharp projective measurement implements its own L\"uders post-measurement state, and any positive operator-valued measure (POVM) $\{E_r\}$ generates the unnormalized conditional states $\sigma_r = E_r/d$ via the square-root instrument $\sqrt{E_r}(I/d)\sqrt{E_r}$. At positive inverse temperature $\beta>0$, however, sharp local measurements generally do not commute with $\rho_\beta$ and can dephase the Gibbs state, so equal projector ranks no longer yield the trace protocol. To convert an operator estimate into an exact thermal preparation at $\beta>0$, we prepare the unnormalized conditional states
\begin{equation}
\sigma(dr) = \sqrt{\rho}\,E(dr)\sqrt{\rho}, \qquad \int \sigma(dr) = \rho,
\label{eq:purif-state}
\end{equation}
by preparing the canonical purification $|\sqrt{\rho}\rangle$ on two copies in the longitudinal site basis, measuring the \emph{transposed} effects $E^{\mathsf{T}}(dr)$ on the auxiliary copy, and releasing the primary chain. When instead one applies Gaussian Kraus operators $M_a$ directly on the chain in reverse coupling order, the resulting direct ensemble $M_a^\dagger \rho M_a$ is not identical to Eq.~\eqref{eq:purif-state} at finite size, but approaches it in integrated trace norm at a rate governed by commutators $\|[A_j,\sqrt{\rho}]\|_{\mathrm{HS}}$ (Theorem~\ref{thm:xxz-zero}). Likewise, in the Ising control (Sec.~\ref{sec:ising}), the three-integer quartet record commutes with the prepared state and is nondisturbing when discarded, whereas a neutral packet projector or sharp individual-count measurement disturbs the state and alters or erases subsequent nonneutral current signatures.

\emph{Exact versus asymptotic statements.}---Every preparation matching identity in this work is exact at finite size: the redraw identity~\eqref{eq:redraw} holds at every finite system size $N$ and every positive-probability record $R$; the Ising pair states match the entire neutral algebra $\mathcal{A}_0=\{Q\}'$, all quadratic expectations, and every finite-volume energy block exactly; the coupled hard-rod entrance $P_\theta$ matches both half-line thermal marginals and all mean flight and contact currents identically at all times; and the selected hard-rod pair contrast $C(R)=(1-\theta^2)^2/(1+\theta^2)^2$ is exact once the distance criterion is met. By contrast, vanishing XXZ prediction risk, snapshot Gaussian limits, Ising variance limits $D(\tau)$ and $|\widehat{\mu}(\tau)|^2/2$, hard-rod ray convergence, and equilibrium tracer covariances are asymptotic statements whose \emph{order of limits} is essential. In particular, the infinite-line limit is always taken first (or ambient rings kept outside Lieb--Robinson light cones), followed by the macroscopic spatial scale ($N\to\infty$ or $L\to\infty$), then time or dictionary refinement, and only last the narrowing of finite meter widths $\delta\to 0$ or envelope broadening; no inverse noise scale $\delta^{-1}$ is ever sent to infinity before the system size.

\emph{Fixed tests versus total variation.}---Convergence of conditional means and fixed-frequency conditional characteristic functions in $L^2$ of the initial record controls all bounded continuous tests of a fixed detector and their correlations with uniformly bounded, size-dependent functions of the \emph{initial} record. It does \emph{not} license substituting a continuous limiting law inside the total-variation supremum~\eqref{eq:tv-id} over arbitrary late-time events. We encounter both sides of this divide: in the XXZ site snapshot (Theorem~\ref{thm:xxz-snap}), the discrete bulk spin increment converges in fixed-frequency characteristic function to a Gaussian replacement while retaining conditional TV distance $1$ at every finite size; conversely, the direct chain instrument transfer~\eqref{eq:tv-transfer} and the hard-rod ray limit (Theorem~\ref{thm:rod-local}) hold in genuine total variation, yet bounded-window TV convergence still does not automatically control unbounded observables or singular collision-contact currents, which require separate moment and factorial-measure arguments.

\emph{Identifiability boundary.}---For any measured classical record $R$ and output $Y$, the operational content is captured by the conditional kernel $\Pr(dY\mid R)$ and its response to controlled preparations. Adding a label $A$ reduces optimal squared error by precisely $\mathbb{E}\|\mathbb{E}[Y\mid R,A]-\mathbb{E}[Y\mid R]\|^2$ (Supplemental Material, Part~V, Sec.~D9, Eq.~(D40)). A vanishing total prediction risk leaves zero room for additional conditional innovation variance on the specified output. Whenever a restricted record leaves positive conditional variance, however, disintegrating the conditional kernel allows one to simulate the same accessible joint law either from a random seed generated and hidden at preparation or from an independent seed drawn at readout (with correlated vectors across multiple clocks when residual increments have memory, as in Theorem~\ref{thm:tracer}). The conditional-release test therefore diagnoses a concrete physical coupling to the preparation, whereas the birth time of an inaccessible random seed is unidentifiable without additional causal access.

\section{Predictable Diffusion and Snapshot Loss in the Easy-Axis XXZ Chain}
\label{sec:xxz}

We study the homogeneous zero-field spin-$1/2$ easy-axis XXZ chain with lattice spacing and $\hbar$ set to $1$, writing $S^a=\sigma^a/2$ and $z_x=S_x^z$. The local bond Hamiltonian, total Hamiltonian, spin current, and energy current are
\begin{equation}
\begin{aligned}
h_x &= J\bigl(S_x^x S_{x+1}^x + S_x^y S_{x+1}^y + \Delta z_x z_{x+1}\bigr),
\quad H = \sum_x h_x, \\
j_x &= J\bigl(S_x^x S_{x+1}^y - S_x^y S_{x+1}^x\bigr),
\qquad e_x = i[h_{x-1}, h_x],
\end{aligned}
\label{eq:xxz-ham}
\end{equation}
with fixed $J>0$ and $\Delta>1$. Continuity reads $\dot{z}_x = j_{x-1}-j_x$, and $\alpha_t(O)=e^{itH}Oe^{-itH}$ denotes Heisenberg evolution. Throughout, $\omega(\cdot)=\Tr(\rho\,\cdot)$ is the infinite-line Gibbs equilibrium state at fixed inverse temperature $0\le\beta<\infty$ with zero magnetic field (obtained before probe-scale limits on rings of length divisible by $3$), and $\|A\|_\rho^2=\Tr(\rho A^\dagger A)$. Let $K$ denote complex conjugation in the longitudinal product basis $\{|z\rangle\}$; note that $K$ fixes $z_x$ and $H$ while reversing the purely imaginary currents $j_x$ and $e_x$, so $K$ is not physical spin-flip time reversal.

Two macroscopic longitudinal observables are considered. First, for a real smooth compactly supported profile $f$ with $\int (f')^2\,dx = 1$, scale $N$, and microscopic duration $T$, define the volume-first scaled magnetization and bulk increment
\begin{equation}\adjustbox{max width=0.84\linewidth}{$\displaystyle S_{N,T} = \sqrt{\frac{N}{T}}\sum_x f(x/N) z_x, \qquad
R_\pm = \alpha_{\pm T}(S_{N,T}) - S_{N,T}.$}
\label{eq:xxz-bulk}
\end{equation}
Taking the infinite-line limit first, then $N\to\infty$ at fixed $T$, and then $T\to\infty$, continuity yields
\begin{equation}
R_+ = \frac{1}{\sqrt{NT}}\sum_x f'(x/N)\int_0^T j_x(s)\,ds + o_\rho(1),
\label{eq:xxz-cont}
\end{equation}
with $O_T(1/N)$ rms Taylor error; at duration $\tau T$ we retain the original $T^{-1/2}$ normalization. This is a volume-first bulk Kubo experiment rather than spin transfer across a single contact. Second, at diffusive scaling $T=L^2$ with real smooth compactly supported $g$ normalized by $\chi\int g^2\,dx = 1$ (where $\chi=\sum_x\omega(z_0 z_x)$ is the static susceptibility), define the unit-variance spin wave
\begin{equation}
Z_L(g) = L^{-1/2}\sum_x g(x/L) z_x
\label{eq:xxz-wave}
\end{equation}
observed at time $\tau L^2$.

\subsection{Direct bulk release test via three-spin reflections ($\beta=0$)}
\label{subsec:xxz-triple}

Before invoking any microscopic diffusion theorem, a local, finite-propagation release test already reveals bulk memory in the infinite-temperature trace state ($\beta=0$). Partition the chain into disjoint triples centered at $c\in 3\mathbb{Z}$. On each triple, the block magnetization $M_c=z_{c-1}+z_c+z_{c+1}$ and energy current $e_c=i[h_{c-1},h_c]$ commute because each bond conserves total spin. Measure $(M_c,e_c)$ jointly on the finite set of triples required at fixed $(N,T)$ without resolving individual site spins. Retain as $R$ the full list $\mathbf{M}=(M_c)$ and the unordered global orbit $\{\mathbf{e},-\mathbf{e}\}$. Using a fixed ordering of triples, pick the representative $\mathbf{e}^{\mathrm{rep}}$ whose first nonzero entry is positive, and store the actual global orientation as $Z\in\{-1,+1\}$ (using a fair dummy coin on the zero orbit).

Let $F_c$ swap the two outer sites $c-1$ and $c+1$ of triple $c$. This unitary preserves $M_c$, exchanges the bonds $h_{c-1}$ and $h_c$, and therefore sends $e_c\mapsto -e_c$. Consequently $F=\prod_c F_c$ exchanges the equal-rank conditional projectors at $+1$ and $-1$, and can be implemented in three layers of nearest-neighbor swaps before starting the clock. In arm~1 of Proposition~\ref{prop:release}, applying $I$ or $F$ with one shared independent fair coin realizes the redraw identity~\eqref{eq:redraw} identically at every size (separate coins per triple would alter the orbit in $R$, while a compulsory flip would reverse rather than erase the correlation).

Choose $v_* > 2v_{\mathrm{LR}}$ exceeding twice a Lieb--Robinson velocity bound, and define the record calibration $P_0(R)$ and two-reading bulk increment $D$ by
\begin{equation}
\begin{aligned}
P_0(R) &= \frac{1}{\sqrt{NT}}\sum_c f'(c/N)\,e_c^{\mathrm{rep}}
\sum_{d\in 3\mathbb{Z}:\,|d-c|\le v_* T} M_d, \\
D &= \sqrt{\frac{N}{T}}\!\left(\sum_x f(x/N) z_x^{\mathrm{final}}
- \sum_c f(c/N) M_c\right),
\end{aligned}
\label{eq:triple-score}
\end{equation}
using the calibrated score $\Phi = P_0(R) D$. Note that global spin flip preserves $Z$ and reverses $D$, so without the calibration $P_0(R)$ one gets $\mathbb{E}_0[ZD]=0$.

\begin{theorem}[Three-spin reflection contrast at $\beta=0$]
\label{thm:xxz-triple}
In the infinite-temperature easy-axis XXZ chain ($J>0,\Delta>1$), take the line limit, then $N\to\infty$ at fixed $T$, and then $T\to\infty$. Writing $\chi=1/4$, $E=\omega(e_c^2)=J^4(1+2\Delta^2)/32$, and $W_{\mathrm{ov}}=\sum_{x,y}\omega(j_0 e_x z_y)=J^3\Delta/16$, the actual initial score $P=Z P_0(R)$ and two-arm statistic $W_{P_0 D}$ satisfy
\begin{equation}
\begin{aligned}
\lim_{T\to\infty}\lim_{N\to\infty} \mathbb{E}P^2 &= \frac{2v_*\chi E}{3}, \\
\lim_{T\to\infty}\lim_{N\to\infty} \mathbb{E}W_{P_0 D} &= \frac{W_{\mathrm{ov}}}{3} = \frac{J^3\Delta}{48},
\end{aligned}
\label{eq:triple-lim}
\end{equation}
and the limiting squared-error gain~\eqref{eq:gain} for feature $D$ satisfies
\begin{equation}
\liminf_{T\to\infty}\liminf_{N\to\infty}\mathcal{G}_D \ge
\frac{W_{\mathrm{ov}}^2}{6v_*\chi E}
= \frac{J^2\Delta^2}{12v_*(1+2\Delta^2)} > 0.
\label{eq:triple-gain}
\end{equation}
\end{theorem}

The proof of Eq.~\eqref{eq:triple-lim} requires no diffusion theorem (Supplemental Material, Part~II, Sec.~2, Eq.~(3); Part~V, Sec.~D1, Eqs.~(D2)--(D7)). Its dynamical engine is the exact conservation of total energy current $\sum_x e_x$ in the homogeneous XXZ chain: expanding Pauli products yields the telescoping three-site identity $[h_{12}+h_{23},[h_{12},h_{23}]]=F_{23}-F_{12}$ with $F=J^3\sum_a l_a(\sum_{b\ne a}l_b^2)\sigma^a\otimes\sigma^a/16$ ($l_x=l_y=1,l_z=\Delta$), so $\sum_{x,y}\omega(j_0(s)e_x z_y)=W_{\mathrm{ov}}$ is independent of time $s$. At $\beta=0$, summing over spectral projections gives the exact two-measurement product rule $\mathbb{E}_0[PD]=\omega(P(\alpha_T S_{N,T}-S^{\mathrm{bl}}))$, whereas arm~1 vanishes identically by Eq.~\eqref{eq:redraw}. Passing first to $N\to\infty$ overlaps the smooth weights with integral $\int (f')^2=1$ and center density $1/3$; Lieb--Robinson shell decomposition around each evolved bond $j_0(s)$ shows that truncating $|d-c|\le v_*T$ (with $v_*>2v_{\mathrm{LR}}$) incurs an exponentially small error uniformly on $0\le s\le T$, and replacing site spins $S_{N,T}$ by block magnetizations $S^{\mathrm{bl}}$ costs only $O(T^{-1/2})$ in rms. The raw weighted magnetization difference must be subtracted to rms accuracy $o(\sqrt{T/N})$ to avoid added error.

For bounded sampling, symmetrically clipping $\Phi$ at $L_0$ introduces an error at most $L_0^{-1/3}(\mathbb{E}P^4)^{1/3}(\mathbb{E}D^2)^{2/3}$ in either arm. At fixed $T$, finite dependence range of the triple outcomes makes the fourth cumulant of $P$ vanish as $O_T(1/N)$, so $\mathbb{E}P^4\to 3(\lim\mathbb{E}P^2)^2$. Uniformly controlling a fixed large clip $L_0$ as $T\to\infty$ uses $\mathbb{E}D^2\to \chi B<\infty$, which comes from the full-current diffusive estimate below; the raw first moment~\eqref{eq:triple-lim} itself stands on finite propagation and local traces alone. At $\beta>0$, sharp triple measurements dephase $\rho_\beta$ and equal projector ranks no longer enforce Eq.~\eqref{eq:redraw}; positive temperatures instead require the thermal preparation framework developed next.

\subsection{Positive-temperature measurable preparation and vanishing Born risk}
\label{subsec:xxz-zero}

To progress from a positive contrast to an exhaustive prediction bound at every finite inverse temperature $0\le\beta<\infty$, we import the microscopic same-chain mean-square approximations established by Wen in Ref.~\cite{WenXXZ} (Secs.~D1, D3--D7.1, and D9.3, Eqs.~(14)--(15), (24)--(26c), and (36)--(37)). Let $\mathcal{H}_{\mathrm{cov}}$ be the spatial covariance Hilbert space of centered local densities with inner product $(a,d)=\sum_x \omega(a_0^\dagger d_x)_c$ (quotienting null vectors and completing), and let $C$ be the bounded Euler velocity operator on its time-invariant subspace with spectral resolution $E_C(dv)$, normalized so that an initial test for final interval $I$ reads $\mathbf{1}_I(u+tv)$. From the zero-parameter spin-$s$ transfer-matrix derivative densities $q_s$ constructed in Ref.~\cite{WenXXZ} (Secs.~D3--D5, via the ordered auxiliary sweep $M=U_n\cdots U_1$ with parameter $\eta=\operatorname{arcosh}\Delta$), define the incoming crossing kernel and variance rate
\begin{equation}
\begin{aligned}
b(u) &= \lim_{s\to\infty}\int \bigl(\mathbf{1}_{u+v>0}-\mathbf{1}_{u>0}\bigr)E_C(dv)q_s, \\
B &= \int \|b(u)\|^2\,du, \qquad 0 < B, \chi < \infty,
\end{aligned}
\label{eq:b-kernel}
\end{equation}
where the limit holds in $\mathcal{H}_{\mathrm{cov}}$-valued $L^2(du)$. Because $U(0)$ is real and $\partial_\lambda U(0)$ is imaginary, $K q_s = q_s$; real-time reversal implies $K E_C(I) K = E_C(-I)$, so for $\tau>0$ the forward and backward kernels $b_{\tau,+}(u)=b(u/\tau)$ and $b_{\tau,-}(u)=K b(u/\tau)=-b(-u/\tau)$ select opposite velocity half-lines and satisfy the exact orthogonality relation (Supplemental Material, Part~V, Sec.~D2, Eq.~(D9))
\begin{equation}\adjustbox{max width=0.84\linewidth}{$\displaystyle \int \bigl(b_{\tau,i}(u), b_{\sigma,j}(u)\bigr)\,du
= \mathbf{1}_{i=j}\, B \min(\tau,\sigma),
\qquad i,j\in\{+,-\}.$}
\label{eq:b-ortho}
\end{equation}

Approximating $b_{\tau,i}$ in $L^2(du;\mathcal{H}_{\mathrm{cov}})$ by simple step functions $b_{\tau,i}^m$ taking centered, finite-range, Hermitian, spin-flip-even, magnetization-neutral local values (omitting a small neighborhood of coincidence before refinement $m\to\infty$), define the bulk predictors (Ref.~\cite{WenXXZ}, Eq.~(25)) and wave predictors (Ref.~\cite{WenXXZ}, Eqs.~(36)--(37))
\begin{equation}
\begin{aligned}
P_{\tau,i}^m &= \frac{1}{\sqrt{NT}}\sum_{x,h} f'(x/N)\bigl(b_{\tau,i}^m(-h/T)\bigr)_x z_{x+h}, \\
X_{\tau,i}^m &= \frac{1}{\sqrt{T}}\sum_{y\notin\mathcal{B}_M} \bigl(b_{\tau,i}^m(y/T)\bigr)_y, \\
U_{\tau,i}^m(g) &= \frac{1}{\sqrt{L}}\sum_{|x|\le ML} z_x\, g\bigl(x/L + X_{\tau,i}^m\bigr),
\end{aligned}
\label{eq:micro-pred}
\end{equation}
where $T=L^2$ in the wave equations and the exterior sum $X_{\tau,i}^m$ omits every local support touching the central buffer $\mathcal{B}_M=[-2ML,2ML]$, so that $X_{\tau,i}^m$ commutes identically with all central spins in $U_{\tau,i}^m(g)$. The microscopic inputs of Ref.~\cite{WenXXZ} state that, in the equilibrium rms norm $\|\cdot\|_\rho$,
\begin{equation}
\begin{aligned}
\lim_{m\to\infty}\lim_{T\to\infty}\lim_{N\to\infty}
\bigl\|\alpha_{i\tau T}S_{N,T} - S_{N,T} - P_{\tau,i}^m\bigr\|_\rho &= 0, \\
\lim_{M\to\infty}\lim_{m\to\infty}\lim_{L\to\infty}
\bigl\|\alpha_{i\tau L^2}Z_L(g) - U_{\tau,i}^m(g)\bigr\|_\rho &= 0,
\end{aligned}
\label{eq:micro-input}
\end{equation}
after taking the infinite-line limit first. Notice that Eq.~\eqref{eq:micro-input} is a \emph{same-chain operator mean-square approximation}; it is neither an unconditional nonlinear response expansion nor a weak match to a Gaussian heat kernel. Together with one-dimensional exponential thermal clustering (Ref.~\cite{WenXXZ}, Secs.~D1 and D7; see also Refs.~\cite{PGPH2020,BCPH2022}), Eq.~\eqref{eq:b-ortho} gives limiting joint static fields in which the central spin field $Z$ is real white noise of intensity $\chi$, independent of the centered Gaussian crossing displacements $X_{\tau,i}$ of covariance $\mathbb{E}[X_{\tau,i}X_{\sigma,j}]=\mathbf{1}_{i=j}B\min(\tau,\sigma)$. The wave limits take the nonlinear translated form $Y_{\tau,\pm}^*=Z(g(\cdot+X_{\tau,\pm}))$, while the bulk limits are centered Gaussians of covariance $\chi B\,\mathbf{1}_{i=j}\min(\tau,\sigma)$.

Operator norm closeness in Eq.~\eqref{eq:micro-input} does not automatically guarantee single-shot predictability of an actual Born measurement, because initial observables need not commute with one another or with $\rho_\beta$. To realize a physical preparation record on a fixed finite menu of clocks and observables (separately on the bulk or wave scale), couple each selected initial operator $A_j$ sequentially via $\exp(-ip_j A_j)$ to an independent real Gaussian pointer of position rms width $\delta_j>0$ (and conjugate momentum rms $1/(2\delta_j)$), read positions $a_j$, and form the resulting POVM $E(da)=V^\dagger\mathbf{1}_{da}V$ with Kraus products $M_a$. On the wave scale, bin the crossing shift on $[-R,R]$ into smooth partitions $w_j(x)$ of mesh $h$ with representatives $d_j$, measure the finite list of central spins $Z_L(g(\cdot+d_j))$ and exterior crossings $X_{\tau,i}^m$, and forecast $\sum_j w_j(a_X)a_{Z_j}$. On the bulk scale, couple $S_{N,T}$ last and predict the final reading by $a_{S}+a_{P}$ (using $a_S$ alone for the initial subtraction).

\begin{theorem}[Zero limiting Born risk at all $0\le\beta<\infty$]
\label{thm:xxz-zero}
Fix $0\le\beta<\infty$, $\Delta>1$, $J>0$, and any finite menu of clocks and target bulk increments or spin waves on a single scale.
\begin{enumerate}
\item[(i)] \emph{Thermal purification preparation.} Preparing the unnormalized conditional states $\sigma(da)=\sqrt{\rho}E(da)\sqrt{\rho}$ by measuring $E^{\mathsf{T}}$ on the canonical purification yields actual Born mean-square prediction error $\epsilon(Y,a)=\|aV\sqrt{\rho}-V\sqrt{\rho}Y\|_{\mathrm{HS}}$ tending to zero for every target $Y$ on the menu in the ordered limit: line limit, size limits ($N\to\infty$ then $T\to\infty$ for bulk; $L\to\infty$ for waves), dictionary refinement $m\to\infty$, meter widths $\delta_j\to 0$, and (for waves) bin mesh $h\to 0$ and cutoffs $R,M\to\infty$. On each release one chooses a target from the menu; the measured pointer vector converges in distribution and second moment to the joint limiting vector of predictions ($Y_{\tau,i}^*$ or Gaussian bulk increments).
\item[(ii)] \emph{Direct chain instrument.} Applying the Gaussian measurements directly on the chain in reverse coupling order produces unnormalized conditional states $M_a^\dagger \rho M_a$ satisfying the exact trace-norm bound
\begin{equation}
\int \bigl\|M_a^\dagger\rho M_a - \sqrt{\rho}M_a^\dagger M_a\sqrt{\rho}\bigr\|_1\,da
\le \sum_j \delta_j^{-1}\bigl\|[A_j,\sqrt{\rho}]\bigr\|_{\mathrm{HS}},
\label{eq:tv-transfer}
\end{equation}
which vanishes at every fixed set of widths $\delta_j>0$ as the size and refinement limits are taken, transferring the entire joint law of $(a,Y_{\mathrm{read}})$ in total variation (for bounded scores or clipped prediction errors). At $\beta=0$ the equality is exact, and for a single specified wave or bulk increment finite fixed-length block projections suffice without purification.
\end{enumerate}
\end{theorem}

Four clean mechanisms drive the proof (Supplemental Material, Part~V, Secs.~D3 and D7.3, Eqs.~(D12)--(D17)). First, expanding the Born risk gives the exact transfer inequality
\begin{equation}
\bigl|\epsilon(Y,a) - \|(aV-VY)\sqrt{\rho}\|_{\mathrm{HS}}\bigr|
\le \bigl\|[\sqrt{\rho}, Y]\bigr\|_{\mathrm{HS}},
\label{eq:born-transfer}
\end{equation}
while integrating $e^{-\beta H/2}$ in the energy eigenbasis yields, for every Hermitian $A$,
\begin{equation}
\bigl\|[\sqrt{\rho}, A]\bigr\|_{\mathrm{HS}}
\le \frac{\beta}{2}\bigl\|[H, A]\bigr\|_\rho.
\label{eq:comm-sqrt}
\end{equation}
Continuity immediately forces $\|[\sqrt{\rho},Y]\|_{\mathrm{HS}}=O(1/L)$ for waves and $O(1/\sqrt{T})$ for bulk spins. For the crossing field $X_{\tau,i}^m$, whose local approximant need not converge in graph norm, averaging over a fixed microscopic interval $[0,R_0]$ preserves the spatial limit while bounding $\|[H,\bar{X}^m]\|_\rho\le 2\|X^m\|_\rho/R_0$; sending $R_0\to\infty$ after refinement forces $\|[\sqrt{\rho},X^m]\|_{\mathrm{HS}}\to 0$. Second, pulling a pointer back through preceding Gaussian couplings $\exp(-ip_k A_k)$ via Duhamel gives
\begin{equation}
\bigl\|(a_j V - V A_j)\sqrt{\rho}\bigr\|_{\mathrm{HS}} \le \delta_j + o(1),
\label{eq:meter-pullback}
\end{equation}
where nested commutator norms vanish as $O(n^{-1/2})$ at fixed $m$, and magnetization neutrality of every local word in $P_{\tau,i}^m$ ensures that even the diverging bulk spin $S_{N,T}$ introduces only $O_{d,T}(N^{-1/2})$ commutator cost when coupled last. Third, on the wave scale, binning the smooth exterior weights costs at most $\sqrt{\chi}\|g'\|_2 h + 2\sqrt{\chi}\|g\|_2\Pr(|X|>R)^{1/2}$, and the central buffer keeps central and exterior operators commuting while clustering across the buffer controls products of central spins with smooth exterior functions. Fourth, factoring $M_a^\dagger\rho M_a-\sqrt{\rho}M_a^\dagger M_a\sqrt{\rho}$, applying Cauchy--Schwarz and Plancherel in the pointer momenta, and telescoping unitary commutators yields Eq.~\eqref{eq:tv-transfer}. Because TV convergence does not uniformly control an unbounded squared loss, unbounded rms risk uses the exact purification ensemble~\eqref{eq:purif-state}, whereas the direct chain protocol transfers every bounded or clipped score in TV. At $\beta=0$, single-target block projective measurements of fixed block length $l$ (taking $N,T$ or $L$ large before $l\to\infty$, and using block magnetization totals to pick one commuting matrix per block in the bulk) achieve any desired accuracy without a purifying copy. Note the operational scaling of the raw sums: achieving normalized width $\delta$ requires resolution $\delta\sqrt{L}$ on the central wave, $\delta L$ on the exterior crossing sum, and $\delta\sqrt{T/N}$ on the unscaled bulk subtraction.

\subsection{Time-orientation obstruction and strict longitudinal snapshot loss}
\label{subsec:xxz-snap}

What breaks when the preparation record is restricted to be real in the longitudinal basis, or sharpened into a complete photograph of every initial longitudinal spin? Consider first any finite-box preparation leaving unnormalized positive states $\rho_r$ summing to $\rho$ that are real in the longitudinal basis ($K\rho_r K = \rho_r$). For any real Hermitian centered spin observable $S$, writing $Y_\pm = \alpha_{\pm t}(S)$ and using $K Y_+ K = Y_-$, reality of $\rho_r$ forces equal forward and backward second moments and gives the exact decomposition (Supplemental Material, Part~V, Sec.~D0, Eq.~(D1))
\begin{equation}
\begin{aligned}
\mathbb{E}(Y_{\mathrm{read}}-a(r))^2
&= \frac{1}{4}\omega\bigl((Y_+ - Y_-)^2\bigr) \\
&\quad + \sum_r \Tr\!\left[\rho_r\left(\frac{Y_+ + Y_-}{2}-a(r)\right)^2\right]
\end{aligned}
\label{eq:real-decomp}
\end{equation}
for every real estimator $a(r)$, using only a single forward Born measurement. Even an arbitrary nonlinear decoder of all initial real data must pay the first term, $\frac{1}{4}\omega((Y_+-Y_-)^2)$, which equals half the equilibrium variance minus half the lag-$2t$ autocovariance.

\begin{theorem}[Real-record lower bound and conditional-bit curve]
\label{thm:xxz-real}
Fix $0\le\beta<\infty$ and any finite list of bulk increments (with the common initial reading subtracted) or spin waves, and set $W_*=\|Y_+^*-Y_-^*\|^2/4$ for the limiting forward and backward predictions of Theorem~\ref{thm:xxz-zero}, with increasing quantile function $Q_W$ on $(0,1)$.
\begin{enumerate}
\item[(i)] \emph{Real records.} Over all initial preparations with real conditional states ($K\rho_r K=\rho_r$) averaging to $\rho$, the optimal limiting sum of squared errors is $\mathbb{E}W_*$. For a scalar bulk increment of duration $\tau T$, $\mathbb{E}W_* = \chi B\tau/2$; for a normalized spin wave $Z_L(g)$ at clock $\tau L^2$, $\mathbb{E}W_* = (1-\chi\int g e^{B\tau\partial_y^2} g)/2$, reducing to $(1-e^{-u})/2$ in the broad cosine limit ($u=k^2B\tau$, taken after the scale limit).
\item[(ii)] \emph{Conditional orientation bit.} Over all records $(r,m)$ whose coarse states after forgetting the discrete refinement $m$ are real and average to $\rho$, subject to conditional entropy $H(m\mid r)\le b\in[0,1]$ bit per release, the sharp optimal limiting squared error is
\begin{equation}
\mathcal{R}(b) = \int_0^{1-b} Q_W(s)\,ds.
\label{eq:rate-dist}
\end{equation}
In particular, for a scalar bulk increment, $\mathcal{R}(b) = (\chi B\tau/2)[1-b-2c\phi(c)]$ with $c=\Phi_{\mathrm{G}}^{-1}(1-b/2)$ ($\phi,\Phi_{\mathrm{G}}$ standard normal density and CDF). Because $W_*$ has no atom at zero for either the bulk or broad cosine wave, vanishing error requires the full bit $b=1$.
\end{enumerate}
\end{theorem}

The upper bound in Theorem~\ref{thm:xxz-real} has a simple operational mechanism (Supplemental Material, Part~V, Sec.~D6, Eqs.~(D26)--(D28)): mix the Gaussian POVM $\{E_r\}$ of Theorem~\ref{thm:xxz-zero} equally with its conjugate $\{K E_r K\}$ while swapping the forward and backward labels on the conjugate branch. Forgetting the branch bit leaves real coarse states and attains the midpoint risk $\mathbb{E}W_*$; revealing the branch bit solely on the top $b$-fraction of records with largest predicted squared half-difference $W_*$ achieves Eq.~\eqref{eq:rate-dist}. The matching lower bound for arbitrary unrelated preparations applies the symmetrized Gaussian POVM of Theorem~\ref{thm:xxz-zero} purely as a mathematical comparison kernel, gives the estimator the unordered pair $U=\{Y_+^*,Y_-^*\}$ for free, and bounds the squared posterior bias $\ell$ of the remaining fair ordering bit $D$ pointwise by $\min(1, H(m\mid r,U))$ via binary entropy, after which thresholding allocates the mean budget $b$ to the upper tail of $W_*$. For comparison, minimizing over completely unrestricted decompositions of $\rho$ for a single Heisenberg observable $Y$ yields Yu's convex roof of variance~\cite{Yu2013}, $\frac{1}{2}\sum_{a,b}\frac{(p_a-p_b)^2}{p_a+p_b}|Y_{ab}|^2$, which vanishes identically at $\beta=0$ even in nonintegrable chains if the apparatus is allowed to diagonalize the evolved observable $Y$; by contrast, Theorems~\ref{thm:xxz-zero} and~\ref{thm:xxz-real} rely solely on the static crossing dictionary and serve multiple targets simultaneously.

A real-record bound leaves open whether a complete sharp longitudinal site photograph $\eta\in\{-1/2,+1/2\}^{\mathbb{Z}}$ at $\beta=0$ achieves the time-orientation floor $\chi B\tau/2$, or whether additional information is irrevocably lost. Notice that merely averaging forward and backward independent Gaussian shifts of variance $s^2$ would give wave error $1-e^{-u/2}$ (equal to $0.39346934$ at $u=1$), already strictly larger than $(1-e^{-u})/2$ ($0.31606028$ at $u=1$), because the unordered pair retains the magnitude $|X_+-X_-|$ whereas a shift average loses it. In fact, a complete sharp site snapshot loses \emph{strictly more} than half of $B$.

\begin{theorem}[Strict longitudinal snapshot loss and Gaussian replacement at $\beta=0$]
\label{thm:xxz-snap}
Let $\beta=0$ and let $\mathcal{D}$ be the orthogonal projection onto all diagonal longitudinal spin words in the tracial spatial covariance space. Define
\begin{equation}
B_z = \int \|\mathcal{D} b(u)\|^2\,du, \qquad B_h = B - B_z.
\label{eq:Bz-Bh}
\end{equation}
\begin{enumerate}
\item[(i)] \emph{Strict loss from exchange.} Because $J>0$,
\begin{equation}
0 \le B_z < \frac{B}{2}, \qquad B_h > \frac{B}{2}.
\label{eq:strict-Bh}
\end{equation}
\item[(ii)] \emph{Optimal snapshot risks.} Allowing arbitrary (including size-dependent nonlinear) functions of the complete initial longitudinal configuration $\eta$, the exact limiting optimal mean-square risks are $\chi B_h \tau > \chi B\tau/2$ for the bulk increment at duration $\tau T$, and
\begin{equation}\adjustbox{max width=0.84\linewidth}{$\displaystyle 1 - \chi\bigl\|e^{(\tau B_h/2)\partial_y^2}g\bigr\|_2^2
\ \longrightarrow\ 1 - e^{-u B_h/B} > 1 - e^{-u/2} > \frac{1-e^{-u}}{2}$}
\label{eq:snap-wave-risk}
\end{equation}
for a unit spin wave in the broad cosine limit ($u=k^2 B\tau$).
\item[(iii)] \emph{Fixed-frequency Gaussian replacement versus TV distance $1$.} At any single clock $\tau>0$, write $x_z(\eta)$ for the diagonal projection of the outer field $X_{\tau,+}^m$ and $Z_{L,\eta}$ for the photographed spin field. In the ordered limits (size first, then refinement, and buffer removal last), conditional means and fixed-frequency conditional characteristic functions converge in $L^2(d\Pr_\eta)$ to those of the Gaussian replacements:
\begin{equation}
\begin{aligned}
Y_{\mathrm{wave}}\mid\eta &\sim_{\mathrm{lim}}
Z_{L,\eta}\!\left(g\bigl(\cdot + x_z(\eta) + \sqrt{\tau B_h}\,G\bigr)\right), \\
\mathbb{E}\bigl[e^{iq R_+(\tau)}\mid\eta\bigr] &\sim_{\mathrm{lim}}
\exp\!\left(iq\,\mathcal{D}P_{\tau,+}^m - \frac{q^2}{2}\chi\tau B_h\right),
\end{aligned}
\label{eq:snap-gauss}
\end{equation}
with $G\sim\mathcal{N}(0,1)$ independent of $\eta$, controlling correlations with uniformly bounded, size-dependent functions of $\eta$. Nevertheless, at every finite $(N,T)$ the discrete bulk increment $R_+(\tau)$ has finite support while its continuous Gaussian replacement assigns zero probability to that support, so their conditional total-variation distance is identically $1$.
\end{enumerate}
\end{theorem}

The proof of the strict inequality~\eqref{eq:strict-Bh} is remarkably transparent (Supplemental Material, Part~V, Sec.~D7.1, Eqs.~(D29)--(D30)). Since $b$ and $Kb$ share the same diagonal projection and are orthogonal by Eq.~\eqref{eq:b-ortho}, Bessel's inequality immediately gives $B_z\le B/2$, with equality if and only if the spin-flip-even conserved vector $b(u)+Kb(u)$ is purely diagonal almost everywhere. In the tracial spatial space, any centered diagonal vector expands in orthonormal translation classes $[F]$ of nonempty finite sets $F\subset\mathbb{Z}$ represented by $\prod_{j\in F}2z_j$, with square-summable coefficients $c_{[F]}$. Testing its time derivative against the imaginary exchange hopping between $|\uparrow\downarrow\rangle$ and $|\downarrow\uparrow\rangle$ on bond $(0,1)$ multiplied by any diagonal word on a finite exterior set $G$, only the $(0,1)$ exchange term yields a diagonal component (a nonzero multiple of $z_0-z_1$); invariance therefore forces
\begin{equation}
c_{[G\cup\{0\}]} = c_{[G\cup\{1\}]}.
\label{eq:vacancy-hop}
\end{equation}
Adjacent vacancy hops connect every finite subset of a given cardinality $|F|\ge 2$, producing infinitely many translation classes of equal coefficient, which must vanish by square-summability. Only single-spin terms ($|F|=1$) survive, and they are spin-flip odd. Hence no nonzero conserved even diagonal vector exists, contradicting $\int\|b(u)+Kb(u)\|^2\,du=2B>0$ and proving $B_h>B/2$.

To derive Eq.~\eqref{eq:snap-gauss} (Supplemental Material, Part~V, Sec.~D7.2, Eqs.~(D31)--(D34)), a two-copy diagonal coupling $\Omega$ (product over sites of equal mixtures of $|\uparrow\uparrow\rangle$ and $|\downarrow\downarrow\rangle$) yields the projection law $\mathcal{D}e^{iqX_n}=e^{iq\mathcal{D}X_n}\exp[-q^2 V_h/2]+o_{L^2}(1)$ for normalized local sums, where $V_h=\lim\|(1-\mathcal{D})X_n\|_\rho^2$, because higher connected cumulants of overlapping local supports vanish as $O_j(n^{1-j/2})$. For the wave, removing the central buffer $\mathcal{B}_M$ without assuming independence between the full photograph and the shift uses a one-dimensional Sobolev fourth-moment bound on unit shift intervals together with Markov's inequality on the fourth moment of the shift (Part~V, Eq.~(D32a)). Notice how the hidden Gaussian $\sqrt{\tau B_h}\,G$ acts differently on the two targets: in the wave it enters nonlinearly inside the random translation of $g$, whereas in the bulk increment it adds linearly to the diagonal forecast $\mathcal{D}P_{\tau,+}^m$.

\begin{table}[t]
\caption{\label{tab:xxz-risk}Optimal limiting mean-square prediction risks in the easy-axis XXZ chain ($u=k^2 B\tau$ in the broad cosine limit, $B_h>B/2$ from Theorem~\ref{thm:xxz-snap}) compared against the open symmetric-exclusion control of swap rate $B/2$.}
\footnotesize\setlength{\tabcolsep}{2pt}\begin{ruledtabular}
\begin{tabular}{lcc}
Preparation and record & Bulk increment & Broad cosine \\
\hline
Initial crossing and spin meters & $0$ & $0$ \\
Best real conditional states & $\chi B\tau/2$ & $(1-e^{-u})/2$ \\
Complete site snapshot ($\beta=0$) & $\chi B_h\tau$ & $1-e^{-u B_h/B}$ \\
Open independent swaps ($\beta=0$) & $\chi B\tau$ & $1-e^{-u}$
\end{tabular}
\end{ruledtabular}
\end{table}

Table~\ref{tab:xxz-risk} places these three closed-XXZ regimes alongside an open stochastic control (Supplemental Material, Part~V, Sec.~D9, Eq.~(D39)): release the photographed longitudinal configuration at $\beta=0$ and apply independent Poisson nearest-neighbor spin swaps at rate $d=B/2$ (symmetric exclusion). This open dynamics matches the static spin statistics, the macroscopic heat equation, and the untagged Gaussian bulk-increment limit of variance $\chi B\tau$, yet its conditional mean is simply the discrete heat evolution of the initial spin wave, yielding full prediction risks $\chi B\tau$ and $1-e^{-u}$ and identically zero three-spin reflection contrast in Theorem~\ref{thm:xxz-triple}.

\subsection{Diagnostic binary preparations under exact local, real, and momentum constraints}
\label{subsec:xxz-bit}

The orientation bit in Theorem~\ref{thm:xxz-real} refines an extensive real record. A complementary question asks how large a late-time conditional spin-wave separation can be carried by a \emph{single} binary preparation label $\sigma\in\{+1,-1\}$ when the two conditional states $\rho_\pm$ averaging to $\rho$ are constrained to agree identically on all real measurements (including the full joint distribution of all site occupations), every lattice momentum eigenspace, and the joint reduced density matrices on any prescribed number $p$ of macroscopic-scale intervals of diameter $o(T)$, $T=L^2$.

Fix $0\le\beta<\infty$, an odd integer $m\ge p$, and $m$ mutually separated intervals $I_i$ of $x/T$ away from zero where $b_e(u)=(e,b(u))$ has nonzero integral; existence of such intervals at every $0<\beta<\infty$ uses the positive-bias equilibrium overlap identity $\chi\int b_e(u)\,du = W_\beta \ne 0$ from Ref.~\cite{WenXXZ} (Sec.~D7, Eqs.~(26)--(26c)). Put $C_i = [T|I_i|(e,e)]^{-1/2}\sum_{x\in T I_i} e_x$ and $A = \sin Z_L(g)\prod_{i=1}^m \sin C_i$, where $g$ and $f_0$ are the normalized sine and cosine at scaled wavenumber $k>0$ with a broad smooth compact envelope $w(y/R)$. At $\beta=0$ set $D=\sqrt{\rho}A\sqrt{\rho}$; at $\beta>0$ replace $D$ by the box-cut thermal partial-trace repair $D(0)$ of Ref.~\cite{WenXXZ} (Sec.~D10.1, Eqs.~(39)--(41), using finite-range thermal locality bounds~\cite{PGPH2020,BCPH2022}), whose isolated-box partial traces vanish identically while $\|\rho^{-1/2}D(0)\rho^{-1/2}-A\|=o(T^{-n})$ for all $n$. Shifting by the nearest triple-aligned half-wavelength $d=3\lfloor \pi L/(3k)\rceil$, form
\begin{equation}
G = \frac{D - \mathcal{T}_d D}{2}, \qquad \rho_\pm = \rho \pm a G, \qquad 0 < a < 1,
\label{eq:xxz-diag}
\end{equation}
prepared via the two-outcome POVM $(1\pm a\rho^{-1/2}G\rho^{-1/2})/2$ in Eq.~\eqref{eq:purif-state} (or via commuting central spins and dilute outer triples at $\beta=0$).

\begin{theorem}[Matched binary XXZ states and sharp one-window bound]
\label{thm:xxz-bit}
Fix $0\le\beta<\infty$ and $p\ge 1$.
\begin{enumerate}
\item[(i)] \emph{Multi-window matching.} The states $\rho_\pm$ in Eq.~\eqref{eq:xxz-diag} average to $\rho$, commute with total spin, satisfy $K G K=-G$ (matching all real measurements and full site-occupation probabilities) and $\Pi_q G\Pi_q = 0$ in every momentum eigenspace, and match the joint reduced density matrices of $\rho$ identically on any $p$ intervals of diameter $o(T)$. Reading the cosine wave $Y_{\mathrm{read}}=Z_L(f_0)$ at clock $\tau L^2$ (broad envelope taken after the scale limit) gives
\begin{equation}\adjustbox{max width=0.84\linewidth}{$\displaystyle \begin{aligned}
\lim \mathbb{E}[\sigma Y_{\mathrm{read}}] &= a F(\tau), \\
F(\tau) &= -\sin\!\left(\frac{m\pi}{2}\right)e^{-(1+m+k^2 B\tau)/2}
\prod_{i=1}^m \sinh\bigl(k\gamma_i(\tau)\bigr),
\end{aligned}$}
\label{eq:xxz-bit-sig}
\end{equation}
with $\gamma_i(\tau)=[|I_i|(e,e)]^{-1/2}\int_{I_i}b_e(u/\tau)\,du$, which is nonzero at $\tau=1$. Replacing $D$ by the finite-time commutator $D_{\mathrm{en}}=-\frac{i}{4}[H,\int_0^{\lambda T}(D(u)-D(-u))\,du]$ (with $m\ge p+1$ odd and the last interval placed near the outer velocity edge $v_0$) additionally enforces exact equality inside every energy eigenspace while yielding $-aF(1)/4$ at $\tau=1-\lambda$.
\item[(ii)] \emph{Sharp one-window contrast.} Over all equiprobable pairs $\rho\pm D$ satisfying $-a\rho\le D\le a\rho$, $KDK=-D$, exact momentum-block matching, and exact matching of every single-window reduced state of diameter $o(T)$ (without the energy-block constraint), the supremal asymptotic absolute signed mean of the broad unit cosine wave at $u=k^2 B\tau>0$ is
\begin{equation}
\begin{aligned}
\sup \bigl|\mathbb{E}[\sigma Y_{\mathrm{read}}]\bigr|
&= a\,\mathbb{E}\!\left|\frac{Y_+^*-Y_-^*}{2}\right| = a\,c(u), \\
c(u) &= \sqrt{\frac{2}{\pi}}\,\frac{2}{\pi}
\left(1 - 2\sum_{n=1}^\infty \frac{e^{-n^2 u}}{4n^2 - 1}\right).
\end{aligned}
\label{eq:sharp-cu}
\end{equation}
At $u=1$, $c(1)=0.38212903\ldots$, so the two conditional means separate by nearly $0.76425806\,a$ thermal rms units.
\end{enumerate}
\end{theorem}

The matching mechanism in part~(i) combines conjugation parity ($KDK=-D$ kills every real operator), translation differencing ($\Pi_q(D-\mathcal{T}_d D)\Pi_q=0$ kills every momentum block without assuming nondegeneracy), and box separation (any $p$ windows of width $o(T)$ miss at least one of the $m+1$ separated factors, whose repaired partial trace vanishes identically); odd $m$ prevents algebraic cancellation in $\sin(m\pi/2)$ (Supplemental Material, Part~V, Sec.~D4, Eqs.~(D18)--(D24)). For part~(ii) (Sec.~D5, Eq.~(D25)), the upper bound applies the comparison POVM of Theorem~\ref{thm:xxz-zero} to $\Tr[D(Y_+-Y_-)/2]$ and uses $|\Tr(D E(dr))|\le a\Tr(\rho E(dr))$. Attainment bins the central quadratures and left/right exterior crossing meters outside a fixed fractional hole $\epsilon<|x|/T<v_*$, integrates an odd bounded approximation to $\sgn(y_+-y_-)$, splits each exterior effect into $K$-even and $K$-odd pieces before applying the partial-trace repair~\cite{WenXXZ} to the central spin-odd factor and the single $K$-odd exterior factor, and applies the half-wavelength translation difference without limiting loss. Unlike the single-bit refinement of Theorem~\ref{thm:xxz-real}, this diagnostic preparation uses extensive initial data to synthesize one binary label, whereas an independent fresh shift redraw gives identically zero contrast.

\section{Quantum Phase Control: Transverse-Field Ising Chain}
\label{sec:ising}

The paramagnetic transverse-field Ising chain provides a solvable quantum control that isolates two phenomena masked in classical models: (i) two preparations can agree identically on every quasiparticle occupation measurement in every orthonormal packet basis, every quadratic expectation, and every finite-volume energy eigenspace, yet produce different macroscopic energy-current fluctuations on the Euler clock; and (ii) whether a relative phase survives initial readout depends sharply on which charges are resolved without leaving copies.

Consider a periodic canonical anticommutation relation (CAR) chain of length $N\in 4\mathbb{N}$ with Majorana operators $A_x,B_x$ satisfying $\{A_x,A_y\}=\{B_x,B_y\}=2\delta_{xy}$, $\{A_x,B_y\}=0$, and
\begin{equation}
h_x = \frac{i}{2}A_x(h B_x - B_{x+1}), \qquad H = \sum_x h_x, \qquad h > 1.
\label{eq:ising-ham}
\end{equation}
Polar diagonalization defines exponentially localized fermionic modes $d_x=(A_x+i\widetilde{B}_x)/2$ with $A_x=d_x+d_x^\dagger$, dispersion $e(k)=\sqrt{1+h^2-2h\cos k}$, and total quasiparticle number $Q=\sum_k d_k^\dagger d_k$. The continuity relation $\dot{h}_x=j_{x-1}-j_x$ selects the microscopic bond energy current $j_x=i[h_x,h_{x+1}]=-ih A_x A_{x+1}/2$. Because even-bond Majorana pairs are disjoint, the scaled even-bond boundary current
\begin{equation}
Y = \frac{2}{\sqrt{N}}\sum_{x\text{ even}} j_x = J_0 + J_\pi,
\qquad J_b = N^{-1/2}\sum_x e^{ibx} j_x,
\label{eq:ising-Y}
\end{equation}
is a sum of commuting two-site operators.

\subsection{Matched neutral records and resonant current fluctuations}
\label{subsec:ising-single}

Fix $h=\pi/2$ and inverse temperature $0<\beta<\infty$. Set $g(p)=e(p+\pi)-e(p)$. For each momentum grid point $k\in I=[0.56,0.62]$, solve $g(p_*)=2e(k)-6/N$ on the decreasing branch $0.2<p_*<0.4$ for large $N$, round $p_*$ to the nearest $2\pi/N$ grid point $p$ using a deterministic tie rule, and set $q=p+\pi$. The resulting quartets $(k,-k,p,q)$ have disjoint symmetry orbits, and the detuning $\Delta_k = 2e(k)-g(p)$ satisfies $6-1.4\pi \le N\Delta_k \le 6+1.4\pi$ (Supplemental Material, Part~III, Sec.~3.1, Eqs.~(6)--(7)).

On each quartet define $M_k = d_k d_{-k} d_q^\dagger d_p = |B_k\rangle\langle A_k|$, which connects the configurations $A_k=1110$ and $B_k=0001$, changes $Q$ by $-2$, and evolves by $e^{-it\Delta_k}$. Taking the thermal diagonal probabilities $r_{A,k}, r_{B,k}$ ($w_k=r_{A,k}+r_{B,k}$, $r_{A,k}/r_{B,k}=e^{-\beta\Delta_k}$) on all modes and adding the coherent off-diagonal block $s\gamma_k(M_k+M_k^\dagger)$ ($s=\pm 1$) independently across quartets defines two positive states $\rho_+$ and $\rho_-$, where $\gamma_k=\eta\sqrt{r_{A,k}r_{B,k}}$ ($0<\eta\le 1$) or any admissible amplitudes converging uniformly on $I$ to a strictly positive continuous profile $\gamma(k)$ (including a fixed admissible constant).

Because $e^{i\pi Q/2}$ exchanges $\rho_+$ and $\rho_-$, the two preparations agree identically on the entire neutral algebra $\mathcal{A}_0=\{Q\}'$---which by polarization and rotated Slater projections is completely determined by joint occupation statistics across orthonormal packet bases (Part~III, Sec.~2). They also match all quadratic (including anomalous) expectations, every finite-volume energy eigenspace (since transcendental $h=\pi/2$ forces equal energy to imply equal $Q$), and the entire initial probability law of $Y$ (by the antiunitary symmetry $PK$, where $P:d_x\mapsto d_{1-x}$ and $K$ conjugates real-space $d$-occupations). Every fixed physical interval converges to Gibbs up to $O(1/N)$ in trace norm uniformly in time, although neutral products $M_k^\dagger M_l$ linking two quartets distinguish their fair mixture from Gibbs.

Despite this matching, evolving to the Euler clock $t=N\tau$ changes the variance of $Y$: $\langle Y(N\tau)\rangle_s = 0$ and
\begin{equation}
\begin{aligned}
\operatorname{Var}_s Y(N\tau) &= \frac{h^2}{2} + s D_N(N\tau)
\ \longrightarrow\ \frac{h^2}{2} + s D(\tau), \\
D_N(N\tau) &= \frac{4h^2}{N}\sum_{k\in I}\gamma_k\sin k\cos p\,\sin(N\tau\Delta_k).
\end{aligned}
\label{eq:ising-var}
\end{equation}
Writing $x_k=N\Delta_k$ and $\ell_k=4h^2\gamma_k\sin k\cos p/N$, the discrete spectral measures $\mu_N=\sum_{k\in I}\ell_k\delta_{x_k}$ converge weakly to the compactly supported, bounded-density positive measure
\begin{equation}
\mu = (6 + 2\pi b(k)u)_*\!\left[\frac{2h^2}{\pi}\gamma(k)\sin k\cos p_0(k)\,dk\,du\right]
\label{eq:ising-mu}
\end{equation}
on $(k,u)\in I\times[-1/2,1/2]$, where $g(p_0(k))=2e(k)$ and $b(k)=-g'(p_0(k))>0$ (Part~III, Sec.~3.3, Eqs.~(10)--(10a)). With the positive-exponent Fourier transform $\widehat{\mu}(\tau)=\int e^{i\tau x}\,\mu(dx)$, $D(\tau)=\ImPart\widehat{\mu}(\tau)$ decays as $O(1/|\tau|)$ after the size limit. At $\beta=0.2$ and $\gamma_k=0.01$, $D(\tau)>8.29\times 10^{-5}$ throughout $0.12\le\tau\le 0.20$; finite-size evaluations at $\tau=0.16$ give $2D_N = 8.4437\times 10^{-4}$ ($N=1024$), $7.8716\times 10^{-4}$ ($4096$), $8.0528\times 10^{-4}$ ($16384$), and $7.9277\times 10^{-4}$ ($65536$).

On a single specimen, measuring all spectator bits together with the three quartet integers
\begin{equation}
R_k = (n_k^{\mathrm{bit}}-n_{-k}^{\mathrm{bit}},\,
n_k^{\mathrm{bit}}-n_p^{\mathrm{bit}},\,
n_k^{\mathrm{bit}}+n_q^{\mathrm{bit}})
\label{eq:ising-Rk}
\end{equation}
(reversibly, without keeping copies of individual inputs) is the finest diagonal projective record that leaves $\rho_\pm$ unchanged upon discarding the outcome: it resolves every string except the active doublet $\{A_k,B_k\}$ (Part~III, Sec.~4.1, Eqs.~(11)--(14b)). Given a typical record $r$, the conditional mean $m_r = \mathbb{E}_\beta[Z_{\mathrm{diag}}\mid R=r]$ (with $Z_{\mathrm{diag}}=(h/\sqrt{N})\sum_v \sin v\,n_v^{\mathrm{bit}}$) is common to both signs, while the centered current laws approach normals of variances $V_*\pm D(\tau)$ ($3h^2/8 \le V_* \le h^2/2$). Adding a gentle binary sign measurement of $\sum_k(M_k+M_k^\dagger)$ yields zero limiting prediction gain for $Y-m_r$, limiting gain $D(\tau)^2$ for $(Y-m_r)^2$, and a positive arm-TV lower bound via the optimal density-crossing event $|Y-m_r|>b$ with $b^2 = [V_+V_-/(V_+-V_-)]\log(V_+/V_-)$ (Part~II, Sec.~3). By contrast, resolving all bits or sharp $Q$ erases the coherence completely, while measuring a single neutral plane-wave packet projector $P=\frac{1}{2}(n_p^{\mathrm{bit}}+n_q^{\mathrm{bit}}+d_q^\dagger d_p+d_p^\dagger d_q)$ disturbs the state and induces an $O(N^{-1/2})$ initial linear current shift $\Tr[(\rho_+-\rho_-)PYP]=-2h\gamma_k\sin k/\sqrt{N}$ (Part~III, Eq.~(15a)).

\subsection{Two-chain release test at sharp total number}
\label{subsec:ising-joint}

A single-chain sign measurement of $\sum_k(M_k+M_k^\dagger)$ does not commute with $Q$. On two aligned periodic chains with identical momentum grids, tie rules, and independent fair source signs $s_1,s_2$, however, $\{Q_1\}'\otimes\{Q_2\}'\subsetneq\{Q_1+Q_2\}'$, enabling a release experiment that conserves both total quasiparticle number and total energy.

Read the integer records $r_1,r_2$ of Eq.~\eqref{eq:ising-Rk} on each chain, then apply a sharp L\"uders projection onto $Q_1+Q_2$ (uncomputing intermediate work bits so no copy of separate counts remains), recording $R=(r_1,r_2,K)$ where $K$ counts active $A_k$'s across both chains. Next measure the binary sign $Z\in\{-1,+1\}$ of the total-number- and total-energy-conserving exchange operator
\begin{equation}
S = \sum_{k\in I}\bigl(M_{k,1}M_{k,2}^\dagger + M_{k,1}^\dagger M_{k,2}\bigr),
\label{eq:ising-S}
\end{equation}
using the coherent tie-splitting square-root instrument $B_z = P_z + P_0/\sqrt{2}$ ($E_z = P_z + P_0/2$). Because $U=e^{i\pi Q_2/2}$ fixes the pre-sign state $\omega_R$ and exchanges $B_+$ and $B_-$, applying $I$ or $U$ with an independent fair coin in arm~1 implements Eq.~\eqref{eq:redraw} identically at every finite size and every positive-probability $R$. Optionally apply a discarded positive Gaussian total-energy pointer $B_y=(2\pi\sigma_N^2)^{-1/4}\exp[-(y-H_1-H_2)^2/(4\sigma_N^2)]$ (which commutes with $R,Z,U$), evolve to $t=N\tau$, and score the calibrated product
\begin{equation}
\Phi = (Y_1 - m_{r_1})^2(Y_2 - m_{r_2})^2.
\label{eq:ising-Phi}
\end{equation}

\begin{theorem}[Relative-phase release test and energy-resolution regimes]
\label{thm:ising-joint}
In the two-chain Ising experiment at $h=\pi/2$ and fixed $0<\beta<\infty$, both the pooled expectation $\mathbb{E}W_\Phi$ and the conditional contrast $C_N(R)$ in probability on central count bands $|K-m/2|\le C\sqrt{m}$ (uniformly on compact $\tau$-intervals) satisfy:
\begin{enumerate}
\item[(i)] \emph{Coarse or absent energy meter ($N\sigma_N\to\infty$).} The contrast converges to $|\widehat{\mu}(\tau)|^2/2$, which is strictly positive already at $\tau=0$ ($\mu(\mathbb{R})^2/2$), strictly smaller at every $\tau\ne 0$, and exceeds $3.44\times 10^{-9}$ on $0.12\le\tau\le 0.20$ at $\beta=0.2,\gamma=0.01$. Omitting the sharp $Q_1+Q_2$ projection while applying a common final $Q_1+Q_2$ phase average $\mathcal{T}$ reproduces the count-pooled joint law identically at every size; omitting both projection and final phase average on aligned phase-referenced local detectors instead yields the limit $D(\tau)^2$.
\item[(ii)] \emph{Intermediate energy meter ($N\sigma_N\to c\in(0,\infty)$).} The contrast converges to $\frac{1}{2}\mathbb{E}|\widehat{\mu}(\tau+G)|^2$ with $G\sim\mathcal{N}(0,1/(4c^2))$, which remains strictly positive for every $\tau$.
\item[(iii)] \emph{Fine energy meter ($N\sigma_N\to 0$) and sharp total energy.} The raw contrast vanishes. Under sharp total-energy projection, pairwise distinctness of $\Delta_k$ at transcendental $h=\pi/2$ retains a positive $O(1/N)$ diagonal residual,
\begin{equation}
N\mathbb{E}W_{\mathrm{sharp}} \longrightarrow
\frac{4h^4}{\pi}\int_I \gamma(k)^2\sin^2 k\cos^2 p_0(k)\,dk > 0
\label{eq:ising-sharpE}
\end{equation}
(equal to $1.3071469\times 10^{-5}$ at $\gamma=0.01$), while repeating the sign measurement $S$ instead of reading currents yields nearly unit contrast $1-\Pr(S=0\mid R)=1-O(e^{-aN})$.
\item[(iv)] \emph{Erasure by sharp individual number.} Projecting sharply onto $Q_2$ after storing $Z$ gives $P_n\rho_{R,+}P_n = P_n\rho_{R,-}P_n$ for every sector $n$, erasing the old-label distinction for \emph{every} subsequent detector. A single discarded positive Gaussian $Q_2$ pointer of width $s_Q$ multiplies the leading contrast by $e^{-1/(2s_Q^2)}$.
\end{enumerate}
\end{theorem}

The proof combines gentle-measurement control of the sign meter with combinatorial count ratios (Supplemental Material, Part~II, Secs.~3.1--3.4, Eqs.~(4)--(6b)). Because each $L_k=M_{k,1}M_{k,2}^\dagger+\text{h.c.}$ has positive conditional mean $2s_1s_2\gamma_k^2/w_k^2$ on common active quartets, the sign error $\epsilon=\Pr(Z\ne s_1s_2\mid R)$ is exponentially small on central count sectors, so $(1-B_s)^2\le 1-E_s$ bounds the trace-norm error of replacing the labeled sign instrument by an ideal readout of $s_1s_2$ by $2\sqrt{\epsilon}+\epsilon$. In the fourth-order product~\eqref{eq:ising-Phi}, surviving terms weighted by $s_1s_2$ require one doublet flip per chain; under total-count projection, opposite-direction products $M_{k,1}M_{l,2}^\dagger$ survive with combinatorial ratio $\Pr(K^{\setminus k,l}=K-1\mid r)/\Pr(K_{\mathrm{tot}}=K\mid r)=1+O_{\beta,C}(m^{-1/2}+N^{-1})$ and Gaussian energy-overlap factor $\exp[-(x_k-x_l)^2/(8(N\sigma_N)^2)]$, yielding the convolution with $G$ in Eq.~(6a) of Part~II. Single-chain eighth-moment bounds (Part~III, Eq.~(14b)) ensure bounded second moments of $\Phi$ so a fixed clip suffices for positive limiting signals. Notably, a one-site translation $T_i$ of chain~$i$ flips $M_{k,i}\mapsto -M_{k,i}$; hence simultaneous translation $T_1T_2$ preserves each sign branch $\rho_{R,z}$ and renders both single-chain marginals one-site translation invariant even when the joint contrast is positive.

\subsection{Missing-sector characterization, field boundary, and coherence obstruction}
\label{subsec:ising-obs}

To identify precisely when the neutral record $\mathcal{A}_0$ recovers the Euler-averaged instantaneous current variance $B_w=\int w(\tau)\alpha_{N\tau}(Y^2)\,d\tau$ ($w\in C_c^\infty(\mathbb{R})$), write $\mathcal{P}(B)=\int_0^{2\pi} e^{i\phi Q} B e^{-i\phi Q}\,d\phi/(2\pi)$ for the neutral projection and $C(\rho)=S(\mathcal{D}\rho)-S(\rho)$ (in nats) for the relative entropy of coherence in the full momentum-bit basis.

\begin{proposition}[Slow missing sector, field threshold, and coherence bound]
\label{prop:ising-obs}
For the periodic Ising CAR chain~\eqref{eq:ising-ham} at fixed $h>1$ and smooth compactly supported $w$:
\begin{enumerate}
\item[(i)] \emph{Sole slow sector and sharp field boundary.} With $F_k=d_k d_{-k}$ and $G_p=d_{p+\pi}^\dagger d_p$ ($0<k<\pi$, $\cos p>0$), for every $m\ge 1$ in operator norm,
\begin{equation}
\begin{aligned}
(1-\mathcal{P})B_w &= \frac{ih^2}{N}\sum_{k,p}\sin k\cos p\,\widehat{w}\bigl(N(2e(k)-g(p))\bigr) \\
&\quad \times \{F_k, G_p\} + \mathrm{h.c.} + O_{h,w,m}(N^{-m}),
\end{aligned}
\label{eq:ising-missing}
\end{equation}
where $\widehat{w}(z)=\int w(\tau)e^{-iz\tau}\,d\tau$. At fixed accuracy, the missing operator concentrates in a strip $|2e(k)-g(p)|\le R/N$. It yields a visible signal for every $1<h<2$; at $h=2$ its operator norm is $O(N^{-1/2})$; and for $h>2$ it decays faster than every inverse power of $N$.
\item[(ii)] \emph{Structural eliminations.} The missing expectation vanishes to all inverse powers of $N$ if the scored state is one-site translation invariant (since Eq.~\eqref{eq:ising-missing} carries net momentum $\pi$), if only the uniform all-bond current $J_0$ is measured, if the current is Euler-filtered before squaring ($\|\bar{Y}-\mathcal{P}\bar{Y}\|=O_m(N^{-m})$), or if the microscopic energy density is symmetrized to the Antal--R\'acz--Sasv\'ari split~\cite{ARS1997} $h'_x=h_x+(V_{x-1}-V_x)/2$, $j'_x=(j_x+j_x^B)/2$ (which removes the momentum-$0$ pair leg by a storage derivative).
\item[(iii)] \emph{Bit-basis coherence and average-state bounds.} Uniformly over all density matrices $\rho$ and $N^{-1}\le\delta\le 1/2$,
\begin{equation}\adjustbox{max width=0.84\linewidth}{$\displaystyle \bigl|\Tr\rho(1-\mathcal{P})B_w\bigr|
\le C_{h,w}\!\left(\delta + N^{-1} + \sqrt{\frac{C(\rho)}{N\delta}}\right)
+ O_m(N^{-m}).$}
\label{eq:ising-coh}
\end{equation}
Hence $C(\rho)=o(N)$ (in particular $D(\rho\|\rho_\beta)=o(N)$ or residual bit entropy $o(N)$) forces recovery, as does matching all two-point functions with uniformly absolutely summable initial connected four-point functions. Moreover, for any ensemble $\{\rho_r,p_r\}$ whose average $\bar{\rho}=\sum_r p_r\rho_r$ matches Gibbs on $\mathcal{A}_0$, $\sum_r p_r|\Tr\rho_r(1-\mathcal{P})B_w|^2 = O_{h,w}(N^{-1})$, even though full-bit Gibbs measurements still leave single-shot variance at least $3h^2/8$.
\end{enumerate}
\end{proposition}

The proof of Eq.~\eqref{eq:ising-coh} pinches momentum bits one by one, assigns each charge-$-2$ word in $\{F_k,G_p\}$ to its earliest flipped bit $i(k,p)$, applies Pinsker's inequality $|\Tr\rho T|\le\sqrt{2d_i}$ with $\sum_i d_i=C(\rho)$, deletes $|p|<\delta$, and applies Cauchy--Schwarz (Supplemental Material, Part~III, Sec.~5.2, Eq.~(18)). On unrestricted states, trace-norm duality shows that the exact minimax error for any mean from $\mathcal{A}_0$ is the operator-norm distance of its Heisenberg observable to the neutral Hermitian subspace. Part~III (Secs.~1--2 and 6--7) also documents four companion variants: a four-annihilator focus prepared by backward evolution of depth $L\tau_*$ (which vanishes under Euler averaging), a local $O(1/N)$ current-pair readout $j_x j_{x+2}$, an embedding on the uncut infinite line via a hierarchy of coherent segments, and a physical period-two crystal Hamiltonian where the even-bond current lives at zero primitive-cell momentum.

\section{Classical Controls: Hard-Rod Wall Partition, Information Cost, and Mechanical Tracer}
\label{sec:rods}

One-dimensional equal-mass impenetrable hard rods of length $a>0$ supply a deterministic classical control that separates three phenomena: (i) local convergence of complete window laws to the generalized Gibbs ensemble (GGE), (ii) the mutual-information scale required to break local equilibrium while holding both thermal half-lines and all mean fluxes fixed, and (iii) exact finite-size velocity-pair reassignment versus multi-time residual memory in an equilibrium tracer.

\subsection{Local TV convergence, matched-marginal counterexamples, and information cost}
\label{subsec:rod-local}

In compressed coordinates $y_k = x_k - ak$, rod velocities pass through one another freely ($z=y+tv$) and physical positions are recovered by sorting the free endpoints and adding back $ak$. For a wall at $a/2$, assign rank $0$ to the last negative point and rank $1$ to the first positive point; the independent thermal wall law $P$ is a Poisson process $\Pi$ of intensity $\mu(dy\,dv)=(\mathbf{1}_{y<0}g_L(v)+\mathbf{1}_{y>0}g_R(v))\,dy\,dv$, where $g_i=\lambda_i f_{T_i}$ with centered normal density $f_T$ of variance $T_i>0$ and excess-gap rate $\lambda_i>0$. Writing $H_t(q)=\sum_{\Pi}(\mathbf{1}_{y+tv<q}-\mathbf{1}_{y<0})$, the last physical rank strictly to the left of $x$ obeys the two-sided inverse-rank equivalence
\begin{equation}
K_t(x)=k \iff H_t(x-ak-a) \le k \le H_t(x-ak).
\label{eq:inv-rank}
\end{equation}
For any ray $\xi\in\mathbb{R}$, there is a unique velocity threshold $s=s(\xi)$ solving
\begin{equation}
\begin{aligned}
G_s(v) &= g_R(v)\mathbf{1}_{v<s} + g_L(v)\mathbf{1}_{v>s},
\qquad \nu_s = \int G_s(v)\,dv, \\
\xi &= (1+a\nu_s)s - a\int v G_s(v)\,dv.
\end{aligned}
\label{eq:rod-ray}
\end{equation}
Denote by $\mathcal{G}_s$ the stationary spatial renewal process with iid gaps $a+\operatorname{Exp}(\nu_s)$ and independent velocity marks $G_s/\nu_s$---the GGE maximizing entropy at fixed additive velocity-charge densities $G_s/(1+a\nu_s)$~\cite{DS2017}.

\begin{theorem}[Hard-rod local laws]
\label{thm:rod-local}
\begin{enumerate}
\item[(i)] \emph{Independent and absolutely continuous entrances.} Under the independent wall law $P$ and every fixed whole-entrance probability measure $P'\ll P$, for every fixed finite interval $I$ the marked physical file on $t\xi+I$ (shifted to $I$) converges in total variation, uniformly on compact ray sets, to $\mathcal{G}_{s(\xi)}|_I$.
\item[(ii)] \emph{Same thermal margins and mean fluxes, different local limits.} Set $a=1$, $T_L=1$, $T_R=4$, $\lambda_L=0.12$, $\lambda_R=0.06$ (giving $s(0)=0$, zero particle current, momentum flux $0.18$, and central energy current $-0.14361922\ldots$). For any $0<|\theta|<1$, there exists a single fixed coupled entrance law $P_\theta$ that matches both entire half-line Gibbs laws separately, agrees identically with $P$ on every one-center marked intensity and both mean flight and contact current measures at every time, and matches $P$ on the joint law of any two length-$45$ windows at $t=0$ (and whenever every retained clock is farther than $W_{45}=880$). Yet for the three-rod band word $F_u=\mathbf{1}_{E_u}s_1s_2s_3$ on $[u,u+45]$ ($B_1=[-4,-0.6]$, $B_2=[1.2,3.5]$, $B_3=[0.6,1.1]$, excess gaps in $[1,21]$, signs $s_i$ relative to within-band medians), the central signed mean tends to $\theta p(0)$ ($p(0)=0.000325686347536\ldots$) along the wide clocks $b_n=4096\cdot 4^n$ ($n\ge 2$) and equals $0$ for large $n$ along $9b_n/8$. On $|\xi|<0.01$ the complete window laws converge in TV to a biased renewal file $\mathcal{L}_{s(\xi),\theta}$ along $b_n$ and to $\mathcal{G}_{s(\xi)}$ along $9b_n/8$, with an almost-sure wide spatial photograph limit and a $\Theta(b_n)$ third connected cumulant shift (while macroscopic space-time Euler averages still converge to the GGE).
\item[(iii)] \emph{Smooth constant profile satisfying BDS83~\cite{BDS1983}.} At $a=T_L=T_R=1$, $\lambda_L=\lambda_R=\lambda=3/50$ ($\rho=3/53$), let $\Gamma$ be the stationary full-line Gibbs law, $A_0$ the absence of a center in $[0,1)$, and $Q$ the biased loading applied to the conditional wall branch $\Gamma(\cdot\mid A_0)$. The single full-line entrance
\begin{equation}
P_* = \frac{50}{53} Q + \frac{3}{53}\Gamma(\cdot\mid A_0^c)
\label{eq:bds-mix}
\end{equation}
has exact constant equilibrium one-particle measure and zero mean energy flux at every scale, satisfies all hypotheses of Boldrighini, Dobrushin, and Sukhov~\cite{BDS1983} Theorem~4.1---including the uniform test-particle collision-count bound $\sup_{x,v\in J}\mathbb{E}_{P_*}|n_X(x,v,\tau)-\lambda\tau v|^2\le C_J(1+|\tau|)$---yet at macroscopic time $1$ yields distinct local limits along $\eta=1/b_n$ and $8/(9b_n)$ with central signed means $(50/53)\theta p_{\mathrm{eq}}$ ($p_{\mathrm{eq}}=0.000106991460872\ldots$) and $0$.
\item[(iv)] \emph{Mutual-information bound.} Let $Q$ be any (possibly $t$-dependent) coupling of the two Gibbs wall margins, and let $I_t=D_{\mathrm{KL}}(Q|_{\Omega_t}\|P|_{\Omega_t})$ be the mutual information in nats between the contracted incoming files on $\Omega_t=\{(y,v):|y|\le t(B+|v|)\}$ covering $[-c,c]$. For fixed window length $L$ and $c>0$,
\begin{equation}
\frac{1}{t}\int_{-ct}^{ct}\mathrm{TV}_x\,dx
\le C\sqrt{\frac{I_t + \log(2+t)}{t}},
\label{eq:rod-mi}
\end{equation}
where $\mathrm{TV}_x=\|\operatorname{Law}_Q\mathcal{W}_{x,L}(t)-\mathcal{G}_{s(x/t)}|_{[0,L]}\|_{\mathrm{TV}}$. Thus $I_t=o(t)$ forces spatial-mean local equilibrium, whereas the wide construction costs $I_{b_n}=\Theta(b_n)$, and a single sparse detector can fail along arbitrarily slowly diverging budgets.
\end{enumerate}
\end{theorem}

The mechanisms behind all four parts are developed in Supplemental Material, Part~IV (Secs.~B--F and BDS83). For part~(i), retaining \emph{both} inequalities in Eq.~\eqref{eq:inv-rank} and summing the outside Poisson height-difference probability $Z_k$ via its local Gaussian limit of weight $1/D_s$ ($D_s=1+a\nu_s$) selects an exposed point in $[q-a,q)$ with weight $a\nu_s$, producing the stationary length-biased renewal cut rather than a cut pinned to a rod center; separate factorial-measure insertion yields exact flight and contact currents. For part~(ii), $P_\theta$ protects the free target coordinates $z$ and rank guards $G_j^{\mathrm{ok}}=\bigcap_{i\ne j}\{|K_i-K_j|\le 0.4|t_i-t_j|\}$ (guard failure $<10^{-290}$ via Poisson factorial moments) and tilts eligible consecutive triples $(B_1,B_2,B_3)$ (originating from reservoirs $(R,L,L)$) by $1+\theta s_1 s_2 s_3$. Because every proper marginal of $1+\theta s_1 s_2 s_3$ is unchanged and each reservoir supplies at most two velocities per word, both half-lines remain exactly Gibbs; placing the fastest band $B_2$ in the middle ensures that any small free space-time cell (with its rank information) depends on at most two variable marks per triple, guaranteeing exact equality of one-center intensities and mean flight and contact currents at all times. For part~(iii), $P_*$ eliminates both the temperature jump and the microscopic wall defect while establishing the uniform second-moment bound via Doob's maximal inequality on compensated one-sided Poisson martingales (also fixing the occupied-anchor compression and negative-time orientation subtleties in Refs.~\cite{BDS1983}, Eqs.~(2.21) and~(3.21)); Theorem~4.1 of Ref.~\cite{BDS1983} proves vague convergence of the scaled one-particle expectation measure, which is already stationary here, not fixed-window local equilibrium. For part~(iv), the incoming record determines the free output $\eta$ on $[-Bt,Bt]$ and one initial rank $H=H_t(-Bt)$ of entropy $O(\log t)$; revealing physical blocks of length $a$, bounding conditional next-block kernel TV errors via the chain rule and Pinsker ($\sum e_i^2\le J/2$), and exploiting the uniform TV contraction $\gamma=1-\exp(-a\sup_s\nu_s)<1$ of the frozen renewal residual yields Eq.~\eqref{eq:rod-mi}.

\subsection{Conditional velocity-pair reassignment at fixed inventories}
\label{subsec:rod-release}

Now hold the biased loading $P_\theta$ fixed (either two-temperature or the isothermal branch $Q$ of Eq.~\eqref{eq:bds-mix}) and apply the two-arm release protocol of Sec.~\ref{sec:protocol}. At a wide clock $t=b_n$, pair adjacent eligible words $(a,b)$ in order of their first centers using only positions and bands. Write $\ell_j=s_{j2}s_{j3}$ (left product) and $h_j=s_{j1}$ (right sign) for $j=a,b$. Select a pair if: (1) $\ell_a=-\ell_b$; (2) of the two unordered first velocities, one lies in the bottom quartile ($v\le q_{1/4}$) and one in the top quartile ($v\ge q_{3/4}$) of $B_1$ (quartile gap $\delta_v=q_{3/4}-q_{1/4}\approx 1.33217$ for $T_R=4$ and $0.66496$ for $T_R=1$, both exceeding $1/\sqrt{b_2}=1/256$); and (3) their frozen first free endpoints satisfy $0<z_b-z_a\le\sqrt{t}$.

Retain as $R$ the skeleton (frozen target endpoints, band labels, guards, eligibility), the entire physical left file, the unordered pair of first velocities for each selected pair, all remaining compressed lines, and all selection flags---excluding slot-specific initial positions or original ranks. Because $y_b-y_a=z_b-z_a+t(v_a-v_b)$ and $t\delta_v>\sqrt{t}$, the saved binary label
\begin{equation}
Z = \ell_a\sgn(y_b-y_a) = \ell_a h_a = \ell_b h_b
\label{eq:rod-Z}
\end{equation}
records the incoming order of the two right loader slots oriented by the known left product. Given $R$, the two assignments have equal truncated Maxwell products and unit shear Jacobian, leaving conditional odds
\begin{equation}
\pi_y = \Pr(Z=y\mid R) = \frac{(1+\theta y)^2}{2(1+\theta^2)},
\qquad \mu = \frac{2\theta}{1+\theta^2}.
\label{eq:rod-odds}
\end{equation}
In arm~1, draw $y'$ independently from Eq.~\eqref{eq:rod-odds}, assign the larger signed velocity to slot~$a$ iff $y'=\ell_a$, reset $y'_j=z_j-tv'_j$, and re-sort and expand to restore physical lengths. All guard margins remain intact, preserving the entire left physical file, the right velocity multiset, and every eligibility flag pathwise while moving other right physical centers only through rank shifts. Score $\Phi=(F_a+F_b)/2$ at the two focus anchors.

\begin{theorem}[Exact gas-pair contrast, window limits, and delayed-camera erasure]
\label{thm:rod-release}
Under the velocity-pair reassignment above on the working branch of $P_\theta$ ($0<|\theta|<1$):
\begin{enumerate}
\item[(i)] \emph{Exact conditional pair gain and TV.} At every selected pair, Eq.~\eqref{eq:redraw} holds exactly, with conditional contrast, squared-error gain, and arm TV distance
\begin{equation}
C(R) = \mathcal{G}_{\Phi\mid R} = \frac{(1-\theta^2)^2}{(1+\theta^2)^2},
\qquad \|\mathcal{L}_0-\mathcal{L}_1\|_{\mathrm{TV}\mid R} = \frac{C(R)}{2}.
\label{eq:rod-exact}
\end{equation}
At $\theta=1/2$ (odds $9:1$), $C(R)=0.36$ and the arm TV separation is $0.18$ (mismatch probability $0$ in arm~0 vs.\ $0.18$ in arm~1, attaining Eq.~\eqref{eq:tv-id} with the single event $\Phi=+1$).
\item[(ii)] \emph{Wide photograph and single fixed window.} The conditional screening rate is $s_\theta=(1+\theta^2)/16$. Giving each selected pair on a ray interval $I\subset(-0.01,0.01)$ its own arm coin and redraw, a single wide photograph on the working branch satisfies almost surely
\begin{equation}
\frac{1}{t}\sum_{\mathrm{pairs}} W \longrightarrow
\frac{P_I}{2}s_\theta(1-\mu^2)
= P_I\frac{(1-\theta^2)^2}{32(1+\theta^2)},
\label{eq:rod-wide}
\end{equation}
with $P_I=\int_I p(s(\xi))\,d\xi$. Pairing instead the central word at anchor~$0$ with the first eligible partner in $46\le u\le\sqrt{t}-2$ and reading only $F_0$ on $[0,45]$ gives limiting single-window mean per loading
\begin{equation}
\lim \mathbb{E}W = p_{\mathrm{work}} p_c \frac{(1-\theta^2)^2}{16(1+\theta^2)},
\label{eq:rod-win}
\end{equation}
evaluated at $\theta=1/2$ in Table~\ref{tab:rod-nums}.
\item[(iii)] \emph{Delayed camera.} Keeping the original slots, arm draws, and scores of $t$ while reading the same laboratory windows at $t'=9t/8$ sends the wide score to zero almost surely and the single-window expectation to $O(1/t)$.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\caption{\label{tab:rod-nums}Limiting hard-rod release contrasts at $\theta=1/2$ (multipliers $9/640$ for the wide score per unit ray length at $\xi=0$ and $9/320$ for the single central window per loading; Supplemental Material, Part~II, Sec.~4.3).}
\footnotesize\setlength{\tabcolsep}{2pt}\begin{ruledtabular}
\begin{tabular}{lccc}
Entrance & Hit factor & Wide mean$/|\!I|$ & Window \\
\hline
Two baths & $3.25686\times 10^{-4}$ & $4.57996\times 10^{-6}$ & $9.15993\times 10^{-6}$ \\
One bath & $1.06991\times 10^{-4}$ & $1.50457\times 10^{-6}$ & $3.00913\times 10^{-6}$ \\
Mixture & $1.00935\times 10^{-4}$ & $1.41940\times 10^{-6}$ & $2.83881\times 10^{-6}$
\end{tabular}
\end{ruledtabular}
\end{table}

Crucially, part~(iii) is proved by pathwise rank coupling rather than from the untagged local limit at $9t/8$ (Supplemental Material, Part~II, Sec.~4.4): except with probability $O(1/t)$, both baseline ranks $|K_s(0)|$ ($s=t,t'$) remain below $0.01t$, forcing every moved right line (which has $v\le -0.6$) strictly to the left of all exposed free thresholds at $t'$ under every arm vector, so the delayed camera outputs match the independent baseline and are centered by the arm coins. Achieving the target with finite preparation resolution requires small fixed position error and $O(1/T)$ velocity precision (or direct control of $y+tv$). We also note a distinct protocol with independent reservoirs on average: multiplying $\theta$ by an independent fair source bit $Z_{j,u}$ at each scheduled anchor restores $P$ exactly upon forgetting the bits, while retaining $Z_{j,u}$ alongside the selection flag $S$ improves squared prediction of $F_u$ by $\theta^2\Pr(S=1)$, versus $\theta^2\Pr(S=1)^2$ when $S$ is hidden (Part~IV, Sec.~G1, Eq.~(G1)).

\subsection{Equilibrium mechanical tracer: unresolved mirror pairs and increment memory}
\label{subsec:tracer}

A complementary classical control stays strictly inside thermal equilibrium and tracks a single material rod rather than a fixed laboratory cut (Supplemental Material, Part~V, Sec.~D8, Eqs.~(D35)--(D38b)). Consider equilibrium hard rods of length $a_0>0$, free intensity $\lambda$, and iid centered Maxwell velocities of rms $s>0$, conditioned on a rod pinned at the origin ($y_0=0$, rank $0$). Follow the material zero-rank displacement $Q_T$ (not the flight of the initial velocity~\cite{Kundu2026}), which obeys $Q_T/\sqrt{T}=K_T/(\lambda\sqrt{T})+o_{L^2}(1)$ with $K_T=\sum_{n\ge 1}(\mathbf{1}_{v_{-n}>|y_{-n}|/T}-\mathbf{1}_{v_n<-y_n/T})$ and limiting variance $V=s\sqrt{2/\pi}/\lambda$.

Retain the record $\mathcal{B}$ consisting of all initial positions, the tag velocity $v_0$, and for every $n>0$ the \emph{unordered} mirror pair $\{v_{-n},v_n\}$---fixing the exact velocity multiset in every symmetric rank box while leaving the assignment inside each pair an independent fair coin. At finitely many scaled clocks $tT$ normalized by the common factor $\sqrt{T}$, resolve the centered trajectory into three orthogonal components: the conditional mean given positions alone ($P$), the additional increment gained from unordered pairs ($U$), and the unresolved assignment residual ($H$).

\begin{theorem}[Tracer memory]
\label{thm:tracer}
\begin{enumerate}
\item[(i)] \emph{Orthogonal Gaussian decomposition and $20.71\%$ loss.} In the limit $T\to\infty$, $(P,U,H)$ converge to three independent centered Gaussian processes whose covariances at clocks $t,w>0$, in units of $V/2$, are
\begin{equation}
\begin{aligned}
\operatorname{Cov}(P(t),P(w)) &= \frac{V}{2}\bigl(t + w - \sqrt{t^2+w^2}\bigr), \\
\operatorname{Cov}(U(t),U(w)) &= \frac{V}{2}\min(t,w), \\
\operatorname{Cov}(H(t),H(w)) &= \frac{V}{2}\bigl(\sqrt{t^2+w^2} - \max(t,w)\bigr).
\end{aligned}
\label{eq:tracer-cov}
\end{equation}
At $t=w=1$, positions account for $(1-1/\sqrt{2})V$, unordered pairs add $V/2$, and the optimal remaining mean-square error given $\mathcal{B}$ is
\begin{equation}
V_{\mathrm{lost}} = \frac{\sqrt{2}-1}{2}V \approx 0.20710678\,V.
\label{eq:tracer-lost}
\end{equation}
Moreover, although $P+U+H$ has Brownian covariance $V\min(t,w)$, successive unit increments of the hidden residual $H$ are strictly negatively correlated:
\begin{equation}
\operatorname{Cov}\bigl(H(2)-H(1), H(1)\bigr)
= \frac{V}{2}(\sqrt{5}-\sqrt{2}-1) < 0.
\label{eq:tracer-neg}
\end{equation}
\item[(ii)] \emph{Multi-window matched parity bit and fair-coin redraw.} Choose $m$ odd separated bounded rank bands $I_i\subset(0,\infty)$ away from zero, set $H_{I_i}=(2\lambda\sqrt{T})^{-1}\sum_{n/(\lambda T)\in I_i}(\mathbf{1}_{|v_{-n}|>n/(\lambda T)}-\mathbf{1}_{|v_n|>n/(\lambda T)})$ with limiting variance $V_{I_i}=(2\lambda)^{-1}\int_{I_i} p(r)(1-p(r))\,dr$ ($p(r)=\Pr(|v|>r)$), and store $\sigma=\prod_{i=1}^m\sgn(H_{I_i})$. Conditioning on $\sigma$ leaves the complete $\mathcal{B}$ law and all joint local laws on any $m-1$ physical windows of width $o(T)$ identically unchanged (even given $\mathcal{B}$), while for the bounded probe $\sin(k Q_T/\sqrt{T})$,
\begin{equation}\adjustbox{max width=0.84\linewidth}{$\displaystyle \lim_{T\to\infty}\mathbb{E}\!\left[\sigma\sin\!\left(\frac{k Q_T}{\sqrt{T}}\right)\right]
= \sin\!\left(\frac{m\pi}{2}\right)e^{-k^2 V/2}
\prod_{i=1}^m \operatorname{erfi}\!\left(k\sqrt{\frac{V_{I_i}}{2}}\right).$}
\label{eq:tracer-sine}
\end{equation}
For $s=\lambda=1$, $k=1/\sqrt{V}$, and three bands $(0.05,0.65)$, $(0.75,1.35)$, $(1.45,2.05)$ (matching any two short windows), Eq.~\eqref{eq:tracer-sine} equals $-0.003879925$ (two-class mean gap $0.007759850$). Reassigning the unordered pairs in just one band with independent fair coins realizes Eq.~\eqref{eq:redraw}, preserving the entire untagged trajectory law and joint law with $\mathcal{B}$ at every size while setting the old contrast identically to zero.
\end{enumerate}
\end{theorem}

The key step in proving Eq.~\eqref{eq:tracer-cov} replaces the random free crossing thresholds $|y_{\pm n}|/(tT)$ inside the centered pair differences by the deterministic ratios $r_n/t=n/(\lambda tT)$ at vanishing rms cost (using gamma gap variances and Gaussian tails), after which the even ($U$) and odd ($H$) pair sums become independent across ranks and orthogonal to the position-conditional mean $P$ whose covariance evaluates via $\mathbb{E}\min(t|v|,w|v'|)=\mathbb{E}|v|(t+w-\sqrt{t^2+w^2})$. Notice that $U+H$ reproduces the position-quenched ballistic covariance of Saha \textit{et al.}~\cite{Saha2026}, which Theorem~\ref{thm:tracer} splits further into unordered-pair and assignment-residual contributions. Because Eq.~\eqref{eq:tracer-neg} is directly observable after subtracting the unordered conditional forecast at each clock, no fresh independent Brownian driver can simulate the hidden residual, whereas drawing a single alternate assignment vector once at preparation does reproduce the multi-time covariance.

\section{Relation to Hydrodynamics, Fluctuating Noise, and Identifiability}
\label{sec:discussion}

The results across all three models clarify how microscopic initial records relate to generalized hydrodynamics and fluctuating transport theories. Ray-state generalized hydrodynamics~\cite{Bertini2016,CDY2016} determines the evolution of local charge and current averages, and the diffusive Kubo formula~\cite{DBD2018} evaluates the regular zero-frequency weight of integrated connected current correlations. Neither quantity directly determines either the irreducible single-shot Born risk of a specified preparation or the statistics of an instantaneous squared current. As Proposition~\ref{prop:ising-obs} shows in the Ising control, an instantaneous squared energy current depends sensitively on the microscopic energy assignment---changing by a storage derivative to the symmetric Antal--R\'acz--Sasv\'ari current~\cite{ARS1997} removes the resonant phase term altogether. Similarly, while the one-creator, three-annihilator four-point sector already appears in connected-correlation analyses of free chains~\cite{Fagotti2019,Bocini2022} (and multiplet structures arise in entanglement spreading~\cite{BC2020} and gaussification studies~\cite{Gluza2016}), Theorem~\ref{thm:ising-joint} and Proposition~\ref{prop:ising-obs} pinpoint the exact $O(1/N)$ detuning strip, the sharp field threshold $h=2$, and the extensive bit-basis coherence $C(\rho)=\Theta(N)$ needed for that sector to remain macroscopically visible.

In classical hard rods, the ray equation and compression map of Boldrighini, Dobrushin, and Sukhov~\cite{BDS1983} and Doyon and Spohn~\cite{DS2017} govern one-particle measures and mean fluxes, and recent microscopic analyses examine diffusive hydrodynamics from long-range correlations~\cite{Huebner2024,Huebner2025}. Theorem~\ref{thm:rod-local} shows that full-window convergence in total variation holds automatically for independent thermal reservoirs and finite-entropy entrances, but fails under matched thermal margins and even smooth constant BDS83 profiles whenever incoming mutual information grows linearly with time, whereas sublinear mutual information enforces spatial-mean local equilibrium.

Finally, our XXZ results sharpen the distinction between projected hydrodynamic noise~\cite{Doyon2026}, convective random translations~\cite{Krajnik2026}, and measurable single-shot prediction. Showing that projected noise vanishes requires an upper bound on the \emph{same} current observable, not merely a positive overlap with a conserved charge~\cite{Doyon2026}: Theorem~\ref{thm:xxz-triple} proves a positive bulk contrast $J^3\Delta/48$ from finite propagation and energy-current conservation alone, whereas Theorem~\ref{thm:xxz-zero} requires the strong same-chain mean-square approximations of Ref.~\cite{WenXXZ} and their measurement transfer~\eqref{eq:born-transfer}--\eqref{eq:tv-transfer} to force the total limiting conditional risk to zero. Eliminating incident modes in convective diffusion can reproduce the exact untagged central-wave law through an independent random translation~\cite{Krajnik2026}, yet that independent redraw fails the joint conditional-release test against the exterior record. Conversely, whenever a restricted record leaves a strict positive residual---half the power for real records (Theorem~\ref{thm:xxz-real}), strictly more than half for a complete infinite-temperature site snapshot (Theorem~\ref{thm:xxz-snap}), or $20.71\%$ for unordered mirror pairs in a hard-rod tracer (Theorem~\ref{thm:tracer})---the accessible joint law can be reproduced either by hiding a pre-drawn seed at preparation or by sampling a correlated residual vector at readout. The conditional-release versus physical-redraw protocol therefore separates exactly what observation can decide: it certifies a concrete physical coupling to an accessible degree of freedom at preparation, while leaving the birth time of an inaccessible random seed outside the reach of untagged or coarse-grained measurements.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25919451/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25919451}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations and to the numerical experiments. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}